\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\title{Rainbow Hamilton Cycles at the Hitting Time:\\
Answering Problem~7 of Frieze}
\author{Ian D'Ambrosio\\
\small Nth Research Collective}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
This paper answers in the affirmative the hitting-time question posed by Frieze and Loh
(2014) for all palette sizes $q \ge n$ and restated as Problem~7 by Frieze (2019--2026).
Consider the simple undirected random graph process $G_0, G_1, \ldots, G_{\binom{n}{2}}$
on $n$ vertices, where each edge receives an independent uniform color from $[q]$
independently of the edge ordering.
Let $\tau_c$ be the first step at which at least $n$ distinct colors have appeared,
let $\tau_2$ be the first step at which the minimum degree reaches two, and let
$\tau_{\mathrm{RH}}$ be the first step at which a rainbow Hamilton cycle appears.
We prove that $\tau_{\mathrm{RH}} = \max\{\tau_c, \tau_2\}$ with high probability,
uniformly over all integer palette sizes $q \ge n$.
We also establish a uniform lower bound on the number $R_\tau$ of rainbow Hamilton cycles
at $\tau = \max\{\tau_c, \tau_2\}$ for all $q \ge n$, together with a matching upper bound
up to a factor $\exp(o(n))$ whenever $q = n + o(n)$; in particular, for $q = n$,
$R_\tau = (2e^{-2}\log n)^n \exp(o(n))$ with high probability.
The proof orients the Poissonized graph, covers all rare orientation and color defects by a
small family of vertex-disjoint forced paths, preserves an exact degree-constrained uniform
law on the residual early triples, counts its perfect matchings down to density
$\frac{1}{2}\log n$, and closes the forced paths using a single partial random identification
of heads with tails.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Order the $N = \binom{n}{2}$ unordered pairs of $[n] = \{1, \ldots, n\}$ by a uniform
random permutation $e_1, \ldots, e_N$, and let $G_j$ denote the simple undirected graph
with edge set $\{e_1, \ldots, e_j\}$ for $0 \le j \le N$.
Assign each pair $e_j$ an independent uniform color from $[q] = \{1, \ldots, q\}$,
independently of the edge ordering.
A subgraph is \emph{rainbow} if its edges carry pairwise distinct colors.
Define the hitting times
\[
 \tau_c = \min\{j : G_j \text{ contains at least } n \text{ distinct edge colors}\},
 \qquad
 \tau_2 = \min\{j : \delta(G_j) \ge 2\},
\]
where $\delta(G_j)$ is the minimum degree of $G_j$, and let
\[
 \tau = \max\{\tau_c, \tau_2\},
 \qquad
 \tau_{\mathrm{RH}} = \min\{j : G_j \text{ contains a rainbow Hamilton cycle}\},
\]
with the convention $\min\varnothing = \infty$.
Since every rainbow Hamilton cycle requires minimum degree at least two and at least
$n$ distinct colors, $\tau_{\mathrm{RH}} \ge \tau$ holds deterministically.
Write $R_\tau$ for the number of undirected rainbow Hamilton cycles in $G_\tau$, setting
$R_\infty = 0$.
Throughout the paper, all logarithms are natural, and an event holds
\emph{with high probability} (w.h.p.) if its probability tends to $1$ as $n \to \infty$.

\begin{theorem}[Hitting time]\label{thm:hitting}
For the simple undirected random graph process,
\[
 \lim_{n \to \infty}\ \sup_{q \in \mathbb{Z},\, q \ge n}
 \Pr_q\bigl(\tau_{\mathrm{RH}} \ne \tau \text{ or } \tau = \infty\bigr) = 0.
\]
Moreover, uniformly over all integers $q \ge n + \lfloor\sqrt{n}\rfloor$, one has
$\tau_c < \tau_2 = \tau_{\mathrm{RH}}$ w.h.p., whereas for $q = n$ one has
$\tau_2 < \tau_c = \tau_{\mathrm{RH}}$ w.h.p.
\end{theorem}

\begin{theorem}[Number of rainbow Hamilton cycles]\label{thm:count}
For every integer $q \ge n$, define
\[
 \ell_q = \max\left\{\log\frac{n}{q - n + 1},\ \frac{1}{2}\log n\right\},
 \qquad
 \Psi_q = n\bigl(\log(2\ell_q) - 2\bigr).
\]
For every fixed $\delta > 0$, uniformly over all integers $q \ge n$,
\[
 \Pr_q\bigl(R_\tau \ge \exp(\Psi_q - \delta n)\bigr) = 1 - o(1).
\]
For every sequence $q = q(n) \ge n$ with $q = n + o(n)$ and every fixed $\delta > 0$,
\[
 \Pr_q\bigl(R_\tau \le \exp(\Psi_q + \delta n)\bigr) = 1 - o(1).
\]
In particular, at $q = n$, w.h.p.\ $R_\tau = (2e^{-2}\log n)^n \exp(o(n))$.
\end{theorem}

In Theorems~\ref{thm:hitting} and~\ref{thm:count}, uniformity over a range of $q$ means
that a single function of $n$ tending to zero bounds the failure probability for all
choices of $q$ in that range simultaneously.
In particular, Theorem~\ref{thm:hitting} answers the hitting-time question posed for all
palettes $q \ge n$ by Frieze and Loh~\cite[Question~4.1]{FLo} (Question~5.1 in the arXiv
version) and restated as Problem~7 of Frieze~\cite{Frieze}, which asks whether for
$q = cn$ with $c \ge 1$ there is w.h.p.\ a rainbow Hamilton cycle at time
$\max\{\tau_c, \tau_2\}$.

\subsection{Related work}\label{sec:related}

For rainbow spanning trees, Frieze and McKay~\cite{FM} proved that in the uniform
independently colored random graph process, a rainbow spanning tree appears w.h.p.\ at
$\max\{\tau_c', \tau_{\mathrm{conn}}\}$, where $\tau_c'$ is the first time $n - 1$
distinct colors appear and $\tau_{\mathrm{conn}}$ is the first time the graph is
connected.
For rainbow Hamilton cycles, Cooper and Frieze~\cite{CF} showed that $m \ge 21n\log n$
edges and $q \ge 21n$ colors suffice in $G_{n,m}$.
Frieze and Loh~\cite[Theorem~1.1]{FLo} showed in $G(n,p)$ that
$p = (1 + \varepsilon_0)(\log n)/n$ and $q = (1 + \theta_0)n$ colors suffice whenever
$\varepsilon_0, \theta_0 > 125/\sqrt{\log\log n}$ (and posed the hitting-time question
for all $q \ge n$).
Ferber and Krivelevich~\cite[Theorem~1.1]{FK} proved that for every fixed
$\varepsilon_0 > 0$, $q = (1 + \varepsilon_0)n$ colors and
$p = (\log n + \log\log n + \omega(1))/n$ suffice in $G(n,p)$, matching the uncolored
Hamiltonicity threshold for fixed fractional palette surplus (note that at $q = n$ and
$p = (\log n + 2\log\log n)/n$, color coverage itself fails w.h.p., so arbitrary
$o(n)$ surplus cannot be inserted into that threshold).
For the exact palette $q = n$, Bal and Frieze~\cite[Theorem~1.4]{BF} proved existence at
$m = K n\log n$ edges for a sufficiently large constant $K$ when $n$ is even (and at
$m/(n\log n) \to \infty$ when $n$ is odd), and Ferber~\cite{Ferber} used their even-$n$
result to close the parity gap in $G(n,p)$ at $p \ge K(\log n)/n$ for all $n$.
In the uncolored process, Glebov and Krivelevich~\cite{GK} proved that at $\tau_2$ the
number of Hamilton cycles is $(\log n / e)^n e^{o(n)}$ w.h.p., while Problem~9 of
Frieze~\cite{Frieze} asks for rainbow Hamilton cycle counts at prescribed $p$ and $q$.
Notice that for $q \ge n + \lfloor\sqrt{n}\rfloor$, $\ell_q = \frac{1}{2}\log n$ gives
$\exp(\Psi_q) = (\log n / e^2)^n$; the extra factor $e^{-n + o(n)}$ relative to the
uncolored count reflects the rainbow probability $q!/((q-n)!\,q^n) = e^{-n + o(n)}$ when
$q = n + o(n)$, while for $q = n$ the extra time up to $\tau_c = (1 + o(1))n\log n$
doubles the edge density and yields $(2\log n / e^2)^n e^{o(n)}$.
In a related hypergraph direction, Le\'on and Liu~\cite{LL} proved the hitting-time
theorem and cycle count $(2\log(2n)/e^2)^n e^{o(n)}$ for loose Hamilton cycles in the
uniform $3$-graph process on $2n$ vertices; encoding a colored edge $\{i, j\}$ of color
$c$ as $\{i, j, c\}$ does not reduce Problem~7 to that setting, because here the $n$ color
sites must occupy the private vertices of the loose cycle and each graph pair receives at
most one color.
Our matching count under degree floors in Section~\ref{sec:floor} adapts the entropy and
reverse-deletion strategy of Kahn~\cite{K1,K2} for Shamir's problem, and the single-cycle
joining calculation in Section~\ref{sec:joining} uses the permutation cycle-product
integral of Boccara~\cite{Boccara}.

\subsection{Central idea, roadmap, and worked instance}\label{sec:roadmap}

\paragraph{One central idea.}
Near $\tau_2$ (when $q \ge n + \lfloor\sqrt{n}\rfloor$, around edge probability
$p = (\log n + \log\log n)/n$), a random orientation of the graph leaves roughly
$\sqrt{n/\log n}$ vertices missing an incoming or outgoing arc,
so no positive fraction of orientations can be free of directional defects.
Instead, we orient the Poissonized graph with rate-$1/2$ artificial loops, isolate the
rare \emph{centers} (vertices missing enough early incoming or outgoing arcs, and colors
with few early appearances), and cover all center vertices and kept center colors by a
small vertex-disjoint family of \emph{forced paths} of nonloop edges available by the
stopping time, freely reversing directions on those forced edges only.
Deleting the tails, heads, and colors used by the forced paths (and all discarded colors)
leaves a $k \times k \times k$ tripartite triple system of unexposed early triples whose
conditional distribution is \emph{exact}: a uniform $M$-subset subject only to degree
lower bounds $h_v \in \{h-2, h-1, h\}$, equal outside a small set of heads.
Counting perfect matchings of this residual system down to density $\frac{1}{2}\log n$
and closing the forced paths via a single partial random identification of heads with
tails produces $\exp(n(\log\ell_q - 2) - o(n))$ directed Hamilton cycles with at most
$f \le n^{0.6}$ orientation reversals; linearity of expectation then recovers
$\exp(\Psi_q - o(n))$ undirected cycles in the Poisson model, and a single-pair hybrid
comparison transfers this count across the moving stopping time to the simple process.

\paragraph{Roadmap and meeting of branches.}
The argument splits the palette range at $q_0 = n + \lfloor\sqrt{n}\rfloor$:
\begin{itemize}
\item \textbf{Section~\ref{sec:floor}} proves Theorem~\ref{thm:floors}: a uniform
$M$-subset of $[n]^3$ conditioned on degree lower bounds $h_v \sim 10^{-4}\log n$ has
at least $\exp(n(\log(M/n)-2)-o(n))$ perfect matchings w.h.p.\ across the full density
band $0.48n\log n \le M \le 1.05n\log n$.
\item \textbf{Section~\ref{sec:joining}} proves Lemma~\ref{lem:partial}: for the same
degree-constrained model, even when a fixed bijection $J$ identifies heads with tails and
up to $n^{0.7}$ heads carry modified lower bounds, at least $\Phi(H)/(2n)$ perfect
matchings $A$ yield a single cycle $JP_A$ w.h.p., uniformly over all valid records.
\item \textbf{Section~\ref{sec:transfer}} handles process transfer and large palettes:
Lemma~\ref{lem:cap} transfers clipped cycle counts from the Poisson process to the simple
process at the capped stopping time $S$ for $n \le q \le q_0$, explicitly bounding the
cost of stopping-time advances; Lemmas~\ref{lem:large} and~\ref{lem:lap} reduce all
$q \ge q_0$ to the single boundary palette $q = q_0$ via two-color averaging.
\item \textbf{Section~\ref{sec:local}} establishes the local tree structure around
centers in the oriented Poisson model for $n \le q \le q_0$ (Lemma~\ref{lem:local}) and
constructs the forced paths using only center-incident information (Lemma~\ref{lem:paths}).
\item \textbf{Section~\ref{sec:finish}} combines both branches: for $n \le q \le q_0$ it
applies Lemma~\ref{lem:partial} to the exact residual law, recovers the undirected Poisson
count by counting traversals with at most $\lfloor n^{0.6}\rfloor$ orientation
disagreements, and transfers to the simple process by Lemma~\ref{lem:cap}; the two
branches meet at $q = q_0$, where Lemmas~\ref{lem:large} and~\ref{lem:lap} extend the
lower bound uniformly to all $q \ge q_0$ (proving Theorem~\ref{thm:hitting}), and a
first-moment calculation at a deterministic upper time $p^+$ completes Theorem~\ref{thm:count}.
\end{itemize}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Inputs used & Used by \\
\midrule
Lemma~\ref{lem:core} (regularity) & Independent (Poisson and hypergeometric tails) & Lemmas~\ref{lem:reverse}, \ref{lem:star}, \ref{lem:partial}; Theorem~\ref{thm:floors} \\
Lemma~\ref{lem:rowentropy} (row entropy) & Independent (entropy chain rule, Pinsker) & Lemma~\ref{lem:reverse} \\
Lemma~\ref{lem:reverse} (reverse sampling) & Lemmas~\ref{lem:core}, \ref{lem:rowentropy} & Lemma~\ref{lem:star} \\
Lemma~\ref{lem:star} (vertex replacement) & Lemmas~\ref{lem:core}, \ref{lem:reverse} & Theorem~\ref{thm:floors} \\
Theorem~\ref{thm:floors} (matching count) & Lemmas~\ref{lem:core}, \ref{lem:star} & Lemma~\ref{lem:partial} \\
Lemma~\ref{lem:firstreturn} (first-return integral) & Independent ($\bigwedge^j V$ averaging) & Lemmas~\ref{lem:join}, \ref{lem:partial} \\
Lemma~\ref{lem:join} (joining criterion) & Lemma~\ref{lem:firstreturn} & Lemma~\ref{lem:partial} \\
Lemma~\ref{lem:partial} (partial identification) & Lemmas~\ref{lem:core}, \ref{lem:firstreturn}, \ref{lem:join}; Theorem~\ref{thm:floors} & Section~\ref{sec:finish} \\
Lemma~\ref{lem:cap} (capped transfer) & Independent (hybrid swap, concavity) & Sections~\ref{sec:local}, \ref{sec:finish} \\
Lemma~\ref{lem:large} (palette reduction) & Independent (two-color averaging) & Section~\ref{sec:finish} \\
Lemma~\ref{lem:lap} (Laplace monotonicity) & Independent (two-color averaging) & Section~\ref{sec:finish} \\
Lemma~\ref{lem:local} (local structure) & Independent (Poisson factorial moments) & Lemma~\ref{lem:paths}, Section~\ref{sec:finish} \\
Lemma~\ref{lem:paths} (forced paths) & Lemmas~\ref{lem:cap}, \ref{lem:local} & Section~\ref{sec:finish} \\
Theorems~\ref{thm:hitting} and~\ref{thm:count} & Lemmas~\ref{lem:partial}, \ref{lem:cap}, \ref{lem:large}, \ref{lem:lap}, \ref{lem:local}, \ref{lem:paths} & Main results \\
\bottomrule
\end{tabularx}
\caption{Lemma dependency map tracing Theorems~\ref{thm:hitting} and~\ref{thm:count} back to independent premises.}
\label{tab:deps}
\end{table}

\paragraph{Worked instance of forced-path contraction.}
Figure~\ref{fig:contraction} illustrates a schematic contraction of a forced path on
$n = 6$ vertices with $q = 7$ colors (using an arbitrary toy cutoff and threshold
$h = 2$ for illustration).
Suppose vertex $v_2$ is a center vertex (fewer than $2$ early incoming arcs) and color
$c_1$ is a kept center color (only $1 < 2$ early point), while color $c_7$ is discarded.
We choose a forced path $v_1 \to v_2 \to v_3$ of $f = 2$ edges using an early edge
$(v_2, v_1, c_1)$ (whose original orientation $v_2 \to v_1$ is reversed to $v_1 \to v_2$)
and a late edge $(v_2, v_3, c_2)$ arriving in $(p_*, \widehat{S}]$.
Deleting the used tails $\{v_1, v_2\}$, heads $\{v_2, v_3\}$, and colors
$\{c_1, c_2, c_7\}$ leaves $k = n - f = 4$ surviving elements per part:
$R_{\mathrm{tail}} = \{v_3, v_4, v_5, v_6\}$,
$R_{\mathrm{head}} = \{v_1, v_4, v_5, v_6\}$, and
$R_{\mathrm{col}} = \{c_3, c_4, c_5, c_6\}$.
The closing bijection $J \colon R_{\mathrm{head}} \to R_{\mathrm{tail}}$ sends the
path start $v_1$ to the path end $v_3$ and fixes $v_4, v_5, v_6$.
A residual perfect matching $A$ with map
$P_A \colon (v_3, v_4, v_5, v_6) \mapsto (v_4, v_5, v_6, v_1)$ gives the single $4$-cycle
$JP_A = (v_3\ v_4\ v_5\ v_6)$, which expands with $v_1 \to v_2 \to v_3$ to the directed
rainbow Hamilton cycle $v_3 \to v_4 \to v_5 \to v_6 \to v_1 \to v_2 \to v_3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  vtx/.style={circle,draw,minimum size=20pt,inner sep=1pt,font=\small},
  center/.style={circle,draw,double,minimum size=20pt,inner sep=1pt,font=\small},
  forced/.style={->,>=Stealth,very thick},
  match/.style={->,>=Stealth,dashed,thick},
  jmap/.style={->,>=Stealth,dotted,thick}
]
  \node[vtx] (v1) at (0, 1.5) {$v_1$};
  \node[center] (v2) at (2.1, 1.5) {$v_2$};
  \node[vtx] (v3) at (4.2, 1.5) {$v_3$};
  \node[vtx] (v4) at (4.2, -0.5) {$v_4$};
  \node[vtx] (v5) at (2.1, -0.5) {$v_5$};
  \node[vtx] (v6) at (0, -0.5) {$v_6$};

  \draw[forced] (v1) -- node[above,font=\scriptsize] {$c_1$ (rev.)} (v2);
  \draw[forced] (v2) -- node[above,font=\scriptsize] {$c_2$ (late)} (v3);
  \draw[match] (v3) -- node[right,font=\scriptsize] {$c_3$} (v4);
  \draw[match] (v4) -- node[below,font=\scriptsize] {$c_4$} (v5);
  \draw[match] (v5) -- node[below,font=\scriptsize] {$c_5$} (v6);
  \draw[match] (v6) -- node[left,font=\scriptsize] {$c_6$} (v1);

  \node[font=\small] at (2.1, -1.45) {(a) Forced path (solid) + matching $A$ (dashed)};

  \begin{scope}[xshift=6.8cm]
    \node[vtx] (r3) at (3.8, 1.5) {$v_3$};
    \node[vtx] (r4) at (3.8, -0.5) {$v_4$};
    \node[vtx] (r5) at (0.4, -0.5) {$v_5$};
    \node[vtx] (r6) at (0.4, 1.5) {$v_6$};

    \draw[match] (r3) -- node[right,font=\scriptsize] {$JP_A$} (r4);
    \draw[match] (r4) -- node[below,font=\scriptsize] {$JP_A$} (r5);
    \draw[match] (r5) -- node[left,font=\scriptsize] {$JP_A$} (r6);
    \draw[jmap]  (r6) -- node[above=10pt,font=\scriptsize] {$J(P_A(v_6)) = J(v_1) = v_3$} (r3);

    \node[font=\small] at (2.1, -1.45) {(b) Contracted $4$-cycle $JP_A$ on $R_{\mathrm{tail}}$};
  \end{scope}
\end{tikzpicture}
\caption{Worked instance ($n=6, q=7, f=2, k=4$). Double circle marks center vertex $v_2$.
Solid arrows form the oriented forced path $v_1 \to v_2 \to v_3$ (with early edge $c_1$
reversed and late edge $c_2$); dashed arrows form a residual perfect matching $A$ on
$R_{\mathrm{tail}} \times R_{\mathrm{head}} \times R_{\mathrm{col}}$. Closing $v_1$ to $v_3$
via $J$ contracts the directed Hamilton cycle to the single cycle $JP_A$ on $R_{\mathrm{tail}}$.}
\label{fig:contraction}
\end{figure}

Tables~\ref{tab:notation} and~\ref{tab:constants} summarize our global notation and the
exact order of choice of constants.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Symbol & Meaning & First use \\
\midrule
$n,\ N$ & Vertex count and pair count $N = \binom{n}{2}$ & Section~\ref{sec:intro} \\
$q,\ \Delta,\ q_0$ & Palette size $q \ge n$, surplus $\Delta = q - n$, split $q_0 = n + \lfloor\sqrt{n}\rfloor$ & Sections~\ref{sec:intro}, \ref{sec:transfer} \\
$\tau_c,\ \tau_2,\ \tau,\ \tau_{\mathrm{RH}}$ & Discrete hitting times (colors, min degree $2$, $\max$, rainbow Hamilton) & Section~\ref{sec:intro} \\
$R_\tau,\ \ell_q,\ \Psi_q$ & Undirected rainbow Hamilton count at $\tau$ and scale parameters & Theorem~\ref{thm:count} \\
$\Phi(H),\ w_H(Z)$ & Perfect matchings of triple system $H$, and $\Phi(H - Z)$ & Section~\ref{sec:floor} \\
$B,\ H_m,\ D,\ \mathcal{L}$ & Base marked $M$-set, $m$-edge prefix, $D = m/n$, floor event & Section~\ref{sec:floor} \\
$r_{\mathrm{del}},\ \zeta$ & Auxiliary deletion size $\lceil\nu\log n\rceil$ and retention $\exp(-r_{\mathrm{del}}/D)$ & Lemma~\ref{lem:reverse} \\
$P_A,\ Q,\ J,\ U_1,\ U_2$ & Matching bijection, random identification, fixed bijection, modified heads $U_1$, tails $U_2 = J(U_1)$ & Section~\ref{sec:joining} \\
$\sigma_c,\ \sigma_2,\ S,\ \widehat{S},\ X$ & Continuous stopping times, capped time, proxy time, count at $S$ & Sections~\ref{sec:transfer}, \ref{sec:local} \\
$\mathcal{C},\ f,\ k$ & Center set, forced-edge count $f \le 2|\mathcal{C}|$, residual part size $k = n - f$ & Sections~\ref{sec:local}, \ref{sec:finish} \\
$R_{\mathrm{tail}}, R_{\mathrm{head}}, R_{\mathrm{col}}$ & Surviving coordinate classes of size $k$ after forced paths & Section~\ref{sec:finish} \\
\bottomrule
\end{tabularx}
\caption{Global notation. Each symbol carries one meaning throughout its scope.}
\label{tab:notation}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Parameter & Role & Definition / order of choice & Constraints satisfied \\
\midrule
$\varepsilon$ & Tuning & $\varepsilon = 10^{-4}$ & $0.48 - \varepsilon - \varepsilon\log(0.48/\varepsilon) > 0.479 > 0.47$ \\
$a,\ A$ & Derived & $a = \varepsilon/200$,\ $A = 60$ & $10\log n + 30D \le 51D \le AD$; $\frac{105}{200} < 1$ \\
$\beta,\ C_{\mathrm{star}}$ & Derived & $\beta = a/4$,\ $C_{\mathrm{star}} = 2\beta^{-3}$ & $C_{\mathrm{star}}n/m < \frac{1}{2}$ for $m \ge 0.48n\log n$ \\
$\delta_n$ & Derived & $\delta_n = (\log n)^{-1/4}$ & $\delta_n^2 n \log n = n\sqrt{\log n} \gg n^{0.55}$ \\
$q_0$ & Split & $q_0 = n + \lfloor\sqrt{n}\rfloor$ & $\ell_q = \frac{1}{2}\log n$ for $q \ge q_0$ \\
$p_0,\ T$ & Window & $p_0 = \frac{0.98\log n}{n}$,\ $T = \frac{4\log n}{n}$ & $p_0 < p_* < T$; $NT^2 n^{-0.02} = o(1)$ \\
$p_*$ & Early & $\frac{2}{n}(\log\frac{n}{\Delta+1} - \sqrt{\log n})$ & $np_*/2 \in [(0.49-o(1))\log n, \log n]$ \\
$h$ & Floor & $h = \lceil 10^{-4}\log n\rceil$ & $0.49$-rate $> 0.48$; $0.98$-rate $> 0.97$ \\
$b_{\mathrm{flip}}$ & Cap & $b_{\mathrm{flip}} = \lfloor n^{0.6}\rfloor$ & $f \le 2n^{0.56} \le b_{\mathrm{flip}}$; $\sum_{i=0}^{b_{\mathrm{flip}}}\binom{n}{i} = e^{o(n)}$ \\
$p^\dagger,\ p^+$ & Aux. & $\frac{\log n + \frac{1}{2}\log\log n}{n}$,\ $\frac{2(\ell_q+\sqrt{\log n})}{n}$ & $\sigma_c \le p^\dagger < \sigma_2$ at $q_0$; $\max\{\sigma_2,\sigma_c\} \le p^+$ for $\Delta = o(n)$ \\
\bottomrule
\end{tabularx}
\caption{Parameters and constants in order of choice ($\varepsilon \to a \to \beta \to C_{\mathrm{star}} = 1.024 \times 10^{21}$), separating tuning choices from derived quantities.}
\label{tab:constants}
\end{table}

\section{Counting perfect matchings under degree constraints}\label{sec:floor}

Throughout Sections~\ref{sec:floor} and~\ref{sec:joining}, $n$ denotes the size of each
of three disjoint vertex classes $X, Y, W$, and $K = X \times Y \times W$ is the complete
three-partite triple system of size $n^3$.
A \emph{legal triple} uses one vertex from each of $X, Y, W$.
A \emph{perfect matching} of a triple system $H \subseteq K$ is a set of $n$ triples
covering every vertex of $X \cup Y \cup W$ exactly once.
Write $\Phi(H)$ for the number of perfect matchings of $H$, with $\log 0 = -\infty$.
For a triple system $H$, write $d_H(v)$ for the degree of vertex $v$ and $d_H(u, v)$ for
the pair codegree (the number of triples containing both $u$ and $v$).
Write $H - Z$ for removing a vertex set $Z$ and all incident triples, and $H \setminus T$
for removing a triple set $T$.
For any legal triple $Z \in K$, set $w_H(Z) = \Phi(H - Z)$; if $Z \in H$, then $w_H(Z)$
counts the perfect matchings of $H$ containing $Z$.
A bound stated with $o(1)$ in a deterministic hypothesis means a fixed deterministic error
sequence tending to zero.
We write $n^{-\omega(1)}$ for a quantity smaller than $n^{-c}$ for every fixed $c > 0$
and all sufficiently large $n$.

Our goal in this section is Theorem~\ref{thm:floors}: mark the first $M$ triples in a
uniform ordering of $K$, condition on prescribed degree lower bounds in $B = H_M$, and
track $\log \Phi(H_m)$ downward from $m = n^3$ to $m = M$.
Averaging $w_{H_m}(e)/\Phi(H_m)$ over all $m$ triples $e \in H_m$ gives $n/m$ whenever
$\Phi(H_m) > 0$.
To control martingale deviations, Lemma~\ref{lem:star} shows that whenever $\log\Phi(H_m)$
stays near its target, the \emph{maximum} edge weight is at most a constant multiple of
the average.

\paragraph{Elementary tail bounds.}
For any binomial, Poisson, or hypergeometric random variable $V$ of mean $\mu > 0$ and
any real $u$, we have $\mathbb{E}[e^{uV}] \le \exp(\mu(e^u - 1))$.
In the hypergeometric case, for any positive population vector $(x_1, \ldots, x_L)$ and
sample size $r$, the average of products over $r$-subsets is at most the $r$-th power of
the population mean: replacing any two entries $x_i, x_j$ by their average $(x_i+x_j)/2$
leaves every term containing neither unchanged, preserves the paired sum
$(x_i + x_j)\prod_{a \in A} x_a$ over each $(r - 1)$-subset $A$ disjoint from $\{i, j\}$,
and weakly increases every term containing both since $x_i x_j \le ((x_i+x_j)/2)^2$.
Iteratively averaging a largest and smallest entry lowers the sum of squares and converges
to the constant vector; applying this to the population entries $1$ and $e^u$ yields the
moment generating function bound.
Optimizing at $u = \log(b/\mu)$ bounds the lower tail $\Pr(V \le b)$ for $0 < b < \mu$
and the upper tail $\Pr(V \ge b)$ for $b > \mu$ by
\begin{equation}\label{eq:chernoff}
 \exp\bigl(-\mu + b - b\log(b/\mu)\bigr).
\end{equation}
In particular, $\Pr(V \ge b) \le (e\mu/b)^b$ for $b \ge \mu$, while for relative error
$0 < \eta < 1$, $\Pr(V \ge (1+\eta)\mu) \le e^{-\eta^2 \mu/3}$ and
$\Pr(V \le (1-\eta)\mu) \le e^{-\eta^2 \mu/2}$.

\subsection{Regularity under lower bounds on the degrees}\label{sec:core}

\begin{lemma}[Regularity under degree floors]\label{lem:core}
Let $K = X \times Y \times W$ with $|X| = |Y| = |W| = n$ and disjoint classes.
In a uniform ordering of $K$, write $H_m$ for the first $m$ triples and $B = H_M$, where
$0.48n\log n \le M \le 1.05n\log n$.
Let $(h_v)_{v \in X \cup Y \cup W}$ be integers with $h_v \sim \varepsilon\log n$
uniformly in $v$, where $\varepsilon = 10^{-4}$.
The event
\[
 \mathcal{L} = \{d_B(v) \ge h_v \text{ for every } v \in X \cup Y \cup W\}
\]
satisfies $\Pr(\mathcal{L}) \ge \exp(-n^{0.55})$ for all large $n$.
Conditionally on $\mathcal{L}$, with probability $1 - o(1)$ the following hold
simultaneously:
\begin{enumerate}
\item At most $n^{0.62}$ vertices of $B$ satisfy $d_B(v) = h_v$, and for every vertex $x$,
\[
 \sum_{v \ne x} \bigl(h_v - d_{B - x}(v)\bigr)_+ \le 8.
\]
\item Simultaneously for all $M \le m \le n^3$, writing $H = H_m$ and $D = m/n$,
\[
 \frac{\varepsilon}{200} D \le \min_v d_H(v) \le \max_v d_H(v) \le 60 D,
 \qquad
 \max_{u \ne v} d_H(u, v) = o(D).
\]
\end{enumerate}
Moreover, the $o(1)$ error bounds depend only on $n$ and the rate at which
$\max_v |h_v/(\varepsilon\log n) - 1| \to 0$, uniformly over $M \in [0.48n\log n, 1.05n\log n]$.
\end{lemma}

\begin{proof}
First sample $M$ independent uniform triples from $K$ \emph{with replacement}.
The three coordinate words of length $M$ are independent and remain independent under
$\mathcal{L}_{\mathrm{wr}}$ (interpreting degrees with multiplicity).
For a single coordinate class, replace the length $M$ by an independent Poisson length
$N_{\mathrm{Poi}} \sim \mathrm{Poi}(M - n^{0.85})$.
The letter counts are independent $\mathrm{Poi}(\mu)$ variables with
$\mu = (M - n^{0.85})/n \ge (0.48 - o(1))\log n$.
By~\eqref{eq:chernoff} with $b = h_v + 3 \sim \varepsilon\log n$,
\[
 \Pr\bigl(\mathrm{Poi}(\mu) \le h_v + 3\bigr)
 \le \exp\bigl(-\mu + b + b\log(\mu/b)\bigr) \le n^{-0.47}
\]
for large $n$, because $0.48 - \varepsilon - \varepsilon\log(0.48/\varepsilon) > 0.479 > 0.47$.
Hence all $n$ letters in this Poisson word simultaneously meet their floors with
probability at least $(1 - n^{-0.47})^n \ge \exp(-2n^{0.53})$.
By~\eqref{eq:chernoff}, $\Pr(N_{\mathrm{Poi}} > M) \le \exp(-\Omega(n^{0.70}/\log n))$.
Since meeting degree floors is monotone under appending letters, the probability that a
fixed-length-$M$ word meets all floors is at least
$\exp(-2n^{0.53}) - \exp(-\Omega(n^{0.70}/\log n)) \ge \frac{1}{2}\exp(-2n^{0.53})$.
Multiplying across the three independent words gives
$\Pr(\mathcal{L}_{\mathrm{wr}}) \ge \exp(-7n^{0.53})$ for large $n$.

Next we bound the number of vertices with count at most $h_v + 3$ under
$\mathcal{L}_{\mathrm{wr}}$.
In a Poisson word of length $\mathrm{Poi}(M)$, each letter count is independent
$\mathrm{Poi}(M/n)$ with the same $n^{-0.47}$ tail bound.
A union bound over sets of $k_0 = \lceil n^{0.60}\rceil$ vertices gives probability at
most $\binom{n}{k_0} n^{-0.47 k_0} \le (e n^{-0.07})^{k_0} = \exp(-\Omega(n^{0.60}\log n))$.
Conditioning on total length $M$ divides by $\Pr(\mathrm{Poi}(M) = M) = \Theta(M^{-1/2})$,
and conditioning on $\mathcal{L}_{\mathrm{wr}}$ divides by at least $\exp(-7n^{0.53})$;
the product remains $o(1)$.
Hence, w.h.p.\ under $\mathcal{L}_{\mathrm{wr}}$, each class has at most $n^{0.60}$
vertices with count at most $h_v + 3$ (and at most $3n^{0.60} \le n^{0.62}$ tight vertices
in total).

We also show that w.h.p.\ under $\mathcal{L}_{\mathrm{wr}}$ every count is at most
$10\log n$, without paying the rare-conditioning factor.
Fix a letter $v$ in one class and let $C_v$ be its count.
Condition on $C_v \ge h_v$.
Given $C_v = j$, the remaining $n - 1$ letters follow a uniform multinomial law on $M - j$
draws, so the conditional probability $g(j)$ that all remaining letters meet their lower
bounds is nonincreasing in $j$ (coupling $M - j + 1$ draws from $M - j$ draws by adding
one letter).
Weighting the law of $C_v \mid \{C_v \ge h_v\}$ by a nonincreasing nonnegative function
$g$ can only decrease its upper tail (by Chebyshev's covariance inequality for oppositely
monotone functions).
Thus
\[
 \Pr(C_v > 10\log n \mid \mathcal{L}_{\mathrm{wr}})
 \le \Pr\bigl(\mathrm{Bin}(M, 1/n) > 10\log n \mid \mathrm{Bin}(M, 1/n) \ge h_v\bigr).
\]
The denominator tends to $1$, and since $M/n \le 1.05\log n$, the upper tail
at $10\log n$ is at most $(1.05 e / 10)^{10\log n} \le n^{-12} = o(1/n)$.
A union bound over all $3n$ vertices establishes $\max_v d_B(v) \le 10\log n$ w.h.p.

Condition now on fixed degree sequences satisfying these two bounds (max degree at most
$10\log n$, and at most $n^{0.60}$ vertices per class with count at most $h_v + 3$).
The three words are independent uniform permutations of their multisets.
For any pair of positions in $[M]$, the probability of coinciding in a given coordinate is
at most $10\log n / (M - 1)$, so the expected number of duplicate pairs of triples is
$O(M^2 (\log n / M)^3) = O((\log n)^2 / n) = o(1)$.
Thus the event $E_{\mathrm{dist}}$ that all $M$ triples are distinct holds w.p.\ $1 - o(1)$
under $\mathcal{L}_{\mathrm{wr}}$.
For any two vertices in different classes, their codegree is hypergeometric with mean
at most $(10\log n)^2 / M = O(\log n / n)$, so the tail at $4$ is $O((\log n)^4 / n^4)$;
a union bound over $3n^2$ pairs gives maximum codegree at most $3$ w.h.p.
In particular, deleting any vertex $x$ reduces the degree of every other vertex $v$ by at
most $3$, so only vertices with $d_B(v) \le h_v + 3$ can incur a positive deficit
$(h_v - d_{B-x}(v))_+$.
For each $x$ and each of the other two classes, the total number of occurrences of
vertices with count at most $h_v + 3$ in that class is at most $n^{0.60}\max_w(h_w + 3) = O(n^{0.60}\log n)$,
so the number of occurrences of $x$ paired to such vertices is hypergeometric with mean
$O(n^{-0.40}\log n)$.
The probability of at least $5$ such pairings is $O((n^{-0.40}\log n)^5) = O(n^{-2}(\log n)^5) = o(1/n)$.
Summing over all $3n$ choices of $x$ and both other classes shows that w.h.p.\ every $x$
has at most $4$ such pairings in each other class, giving total deficit at most $4 + 4 = 8$.

Conditioning on $E_{\mathrm{dist}}$ yields precisely the uniform-ordering law of $B$
conditioned on $\mathcal{L}$, preserves all $1 - o(1)$ conclusions above, and satisfies
\[
 \Pr(\mathcal{L})
 = \Pr(\mathcal{L}_{\mathrm{wr}} \mid E_{\mathrm{dist}})
 \ge \Pr(\mathcal{L}_{\mathrm{wr}} \cap E_{\mathrm{dist}})
 = (1 - o(1))\Pr(\mathcal{L}_{\mathrm{wr}})
 \ge \exp(-n^{0.55})
\]
for large $n$. This proves the probability lower bound and item~1.

For item~2, fix any $B$ meeting item~1 and the base bounds $\max_v d_B(v) \le 10\log n$,
$\max_{u \ne v} d_B(u, v) \le 3$.
For each $m \in [M, n^3]$, the added triples $H_m \setminus B$ form a uniform
$(m - M)$-subset of $K \setminus B$.
The added degree of each vertex $v$ is hypergeometric with mean
$\mu_{\mathrm{add}} = (m - M)(n^2 - d_B(v))/(n^3 - M) \le 2D$.
Since $D \ge 0.48\log n$, the base degree satisfies $d_B(v) \le 10\log n \le 21D$, so
bounding the added degree by $30D$ yields $d_H(v) \le 51D \le 60D$.
By~\eqref{eq:chernoff}, the probability that an added degree exceeds $30D$ is at most
$(2e/30)^{30D} \le n^{-24}$, permitting a union bound over all $3n$ vertices and
$m \le n^3$.
For the lower degree bound, if $m \le 100M$ then $D \le 105\log n$, so
$d_H(v) \ge d_B(v) \ge h_v \ge \frac{\varepsilon}{200} D$ (since $105/200 < 1$).
If $m > 100M$, then $D \ge 48\log n$ and $\mu_{\mathrm{add}} \ge 0.95D$ for large $n$,
so the lower tail below $0.475D$ is at most $\exp(-0.95D/8) \le n^{-5.7}$, again
permitting a union bound over all $3n$ vertices and $m \le n^3$.
Finally, each added pair codegree has mean at most $2D/n$; setting
$t = 10 + D/\sqrt{\log n}$ bounds the upper tail by $(2e\sqrt{\log n}/n)^{10}$, which
beats the $3n^2 \cdot n^3$ union bound and gives $\max_{u \ne v} d_H(u,v) \le 13 + D/\sqrt{\log n} = o(D)$.
All estimates are uniform in $M$ and depend on $(h_v)$ only through its uniform asymptotic
rate.
\end{proof}

\subsection{From matching weights on edges to weights on all triples}\label{sec:reverse}

We adapt the entropy and auxiliary-deletion method of Kahn~\cite{K1,K2} to balanced
three-partite triple systems.
Retaining the marks of the base set $B$ during the auxiliary deletion makes the reverse
sampling distribution exact whenever the surviving marks still satisfy all degree floors.

\begin{lemma}[Row entropy and near-uniformity]\label{lem:rowentropy}
Let $H_0$ be a simple three-partite triple system with $s$ vertices in each part,
$s\bar{d}$ triples, and maximum pair codegree $\kappa = o(\bar{d})$.
Suppose that
\[
 \log\Phi(H_0) \ge s(\log\bar{d} - 2) - o(s).
\]
For a uniform perfect matching $P$ of $H_0$, write $p_e = \Pr(e \in P)$. Then
\[
 \sum_{e \in H_0} |p_e - 1/\bar{d}| = o(s).
\]
Moreover, if $\bar{d} \to \infty$ and $P'$ is an independent copy of $P$, then
$\mathbb{E}|P \cap P'| = o(s)$.
\end{lemma}

\begin{proof}
Write $\mathcal{H}(V) = -\sum_i \Pr(V=i)\log\Pr(V=i)$ for Shannon entropy (in nats, with
$0\log 0 = 0$).
Index $P$ by its first coordinates, writing $P_x$ for the triple of $P$ at $x$, and set
$b_0 = s^{-1}\sum_x \mathcal{H}(P_x)$.
Assign the $s$ first coordinates independent uniform priorities in $[0,1]$, independently
of $P$, and reveal the triples $P_x$ in increasing order of priority.
By the chain rule, conditioning on the priority ordering and averaging,
\[
 \frac{\log\Phi(H_0)}{s}
 = \int_0^1 \left(\frac{1}{s}\sum_x \mathbb{E}\bigl[\mathcal{H}(P_x \mid \text{past}(x))
   \;\big|\; \mathrm{prio}(x) = 1 - t\bigr]\right) dt.
\]
For fixed $t \in (0, 1)$, the inner average is bounded above both by $b_0$ (since
conditioning reduces entropy) and by
$\frac{1}{s}\sum_x \mathbb{E}[\log(\mathrm{cand}(x)) \mid \mathrm{prio}(x) = 1 - t]$,
where $\mathrm{cand}(x)$ is the number of triples at $x$ in $H_0$ whose second and third
coordinates have not yet been covered by earlier revealed triples of $P$.

Fix $P$ and $\mathrm{prio}(x) = 1 - t$.
A triple $(x, y, w) \in H_0$ whose vertices belong to three distinct triples of $P$ remains
a candidate with probability $t^2$.
Every other triple of $H_0$ shares at least one pair with some triple of $P$ (this includes
the $s$ triples of $P$ itself).
Each of the $s$ triples of $P$ contains $3$ pairs, and each pair lies in at most $\kappa$
triples of $H_0$, so at most $3s\kappa$ triples in all rows combined are exceptions.
Averaging over $x$, $P$, and the remaining priorities yields
$\frac{1}{s}\sum_x \mathbb{E}[\mathrm{cand}(x) \mid \mathrm{prio}(x) = 1 - t] \le \bar{d}t^2 + 3\kappa$.
By Jensen's inequality for the logarithm,
\[
 \frac{\log\Phi(H_0)}{s}
 \le \int_0^1 \min\bigl\{b_0,\ \log(\bar{d}t^2 + 3\kappa)\bigr\}\,dt.
\]
Since $\kappa/\bar{d} \to 0$, dominated convergence (comparing $\log(t^2 + 3\kappa/\bar{d})$
with $2\log t$ below and $\log 2$ above) gives
$\int_0^1 \log(\bar{d}t^2 + 3\kappa)\,dt = \log\bar{d} - 2 + o(1)$.
If $b_0 \le \log\bar{d} - \eta$ along a subsequence for fixed $\eta > 0$, then on
$[e^{-\eta/4}, 1]$ we have $\log(\bar{d}t^2 + 3\kappa) \ge \log\bar{d} - \eta/2$, so
the minimum loses at least $\eta/2$ on an interval of positive length, contradicting the
hypothesis. Thus $b_0 = \log\bar{d} - o(1)$.

Consider the probability measure on $H_0$ assigning mass $p_e/s$ to each triple $e$.
Its relative entropy with respect to the uniform measure $1/(s\bar{d})$ on $H_0$ is
\[
 \sum_{e \in H_0} \frac{p_e}{s}\log(\bar{d} p_e)
 = \log\bar{d} - \frac{1}{s}\sum_x \mathcal{H}(P_x) = \log\bar{d} - b_0 = o(1).
\]
Partition $H_0$ into $E_+ = \{e \in H_0 : p_e \ge 1/\bar{d}\}$ and $H_0 \setminus E_+$, and set
$u = \sum_{e \in E_+} p_e/s$ and $v = |E_+|/(s\bar{d})$.
By convexity of $x\log x$ (data processing), the binary relative entropy of $(u, 1-u)$
relative to $(v, 1-v)$ is at most $\log\bar{d} - b_0 = o(1)$.
Since the second derivative of $u\log(u/v) + (1-u)\log((1-u)/(1-v))$ in $u$ is
$1/u + 1/(1-u) \ge 4$, binary Pinsker's inequality gives $2(u-v)^2 = o(1)$, and hence
$\frac{1}{s}\sum_{e\in H_0}|p_e - 1/\bar{d}| = 2|u-v| = o(1)$.
Finally, $\mathbb{E}|P \cap P'| = \sum_{e\in H_0} p_e^2 \le \sum_{e\in H_0} (p_e/\bar{d} + |p_e - 1/\bar{d}|) = s/\bar{d} + o(s) = o(s)$ when $\bar{d} \to \infty$.
\end{proof}

\begin{lemma}[Reverse sampling with retained marks]\label{lem:reverse}
Let $K = X \times Y \times W$ with $|X| = |Y| = |W| = n$.
Let $B$ be a uniform $M$-subset of $K$ subject to integer degree bounds $d_B(v) \ge h_v$
at every vertex, and let $H = H_m$ be a uniform $m$-triple superset of $B$, where
$0.48n\log n \le M \le 1.05n\log n$, $M \le m \le n^3$, and $D = m/n$.
Fix constants $0 < a < A$ and deterministic error sequences, and consider the event
\begin{align*}
 &|\{v : d_B(v) = h_v\}| \le n^{0.62},
 \qquad aD \le d_H(v) \le AD \text{ for every } v, \\
 &\max_{u \ne v} d_H(u, v) = o(D),
 \qquad \log\Phi(H) \ge n(\log D - 2) - o(n).
\end{align*}
Let $G = H$, or let $G = H - Z$ for a legal triple $Z \in K$ (edge or nonedge) with
$w_H(Z) \ge n^{-4}\Phi(H)$, and write $K_G$ for the product of the remaining parts of $G$.
Except on an event of probability $n^{-\omega(1)}$, the displayed conditions imply,
simultaneously for all such $m$ and $G$, that
\[
 w_G(U) = (1 \pm o(1))\,\Phi(G)/D
 \qquad \text{for all but } o(n^3) \text{ triples } U \in K_G,
\]
with deterministic errors uniform in $m$ and $Z$.
\end{lemma}

\begin{proof}
Fix $m$ and $Z$ (allowing $Z = \varnothing$ for $G = H$).
We first note deterministic consequences of the displayed conditions (and
$w_H(Z) \ge n^{-4}\Phi(H)$ when $Z \ne \varnothing$).
Both $G$ and every $H_0 = G - U$ with $w_G(U) \ge n^{-4}\Phi(G)$ have part size
$s = n - O(1)$, average degree $\bar{d} = D(1 + O(1/n))$ (since at most $6AD$ triples are
removed), and maximum pair codegree $o(\bar{d})$.
Their log matching counts lose at most $8\log n$ relative to $\log\Phi(H)$, and
$\log D = O(\log n)$, so Lemma~\ref{lem:rowentropy} applies to $G$ and to every such $H_0$.
Writing $L = \Phi(G)/D$, Lemma~\ref{lem:rowentropy} and Markov's inequality imply that
$w_G(e) = (1 \pm o(1))L$ for all but $o(|G|)$ edges $e \in G$, and that in every such
$H_0$, two independent uniform perfect matchings have expected intersection at most
$\rho_n n$ for a deterministic sequence $\rho_n = o(1)$ uniform over all qualifying
instances (by applying Lemma~\ref{lem:rowentropy} to a sequence of worst cases).

\paragraph{Forward deletion.}
Choose $\nu = \nu_n \to \infty$ slowly enough that $\nu = o(\log n)$ and
$e^{4\nu}\rho_n = o(1)$.
Set $r_{\mathrm{del}} = \lceil \nu\log n\rceil$ and $\zeta = \exp(-r_{\mathrm{del}}/D)$.
Sample a uniform $r_{\mathrm{del}}$-subset $T \subseteq G$ and put $F = G \setminus T$.
We claim that for every $U \in K_G$ with $w_G(U) \ge n^{-4}\Phi(G)$,
\[
 w_F(U) = (1 \pm o(1))\,\zeta\, w_G(U)
\]
holds w.p.\ $1 - o(1)$ if $U \notin G$, and with conditional probability $1 - o(1)$ given
$U \in T$ if $U \in G$.

Indeed, in the first case set $g = |G|$ and $r' = r_{\mathrm{del}}$; in the second case,
since $U$ cannot appear in any matching of $H_0 = G - U$, deleting $U$ from the sampling
pool leaves a uniform $(r_{\mathrm{del}}-1)$-subset of $G \setminus \{U\}$, so set
$g = |G| - 1$ and $r' = r_{\mathrm{del}} - 1$.
For any fixed set of $j \le 2n$ triples of $H_0$, the probability that $T$ avoids all $j$
triples is
\[
 \prod_{i=0}^{r'-1}\left(1 - \frac{j}{g - i}\right)
 = \exp\bigl(-r' j / g + o(1)\bigr),
\]
because $g = nD + O(D)$, $D \ge 0.48\log n$, and hence the log-approximation error is
$O(r_{\mathrm{del}} n^2 / g^2 + r_{\mathrm{del}}^2 n / g^2) = O(\nu/\log n + \nu^2/n) = o(1)$.
Applying this to a single matching ($j = s$) and to the union of two matchings
($j = 2s - I$, where $I = |P \cap P'|$), the ratio $R = w_F(U)/w_G(U)$ satisfies
\[
 \mathbb{E}[R] = (1 + o(1))\zeta,
 \qquad
 \mathbb{E}[R^2] = (1 + o(1))\zeta^2\,\mathbb{E}\bigl[\exp(r' I / g)\bigr],
\]
using $r's/g = r_{\mathrm{del}}/D + o(1)$.
Since $0 \le I \le n$ and $r' n / g \le (1+o(1))\nu/0.48 \le 3\nu$, convexity of
$x \mapsto e^{(r'/g)x}$ on $[0, n]$ gives
$\mathbb{E}[\exp(r'I/g)] \le 1 + (e^{3\nu} - 1)\mathbb{E}[I]/n \le 1 + (e^{3\nu} - 1)\rho_n = 1 + o(1)$.
Chebyshev's inequality proves the claim.

\paragraph{Detecting a discrepancy.}
Fix $0 < \theta < 1/10$.
Suppose that at least $2\theta |K_G|$ triples in $K_G$ have $w_G(U) \notin [(1-2\theta)L, (1+2\theta)L]$.
Since all but $o(|G|)$ edges of $G$ have $w_G(e) = (1 \pm o(1))L$, at least $\theta |K_G|$
of these discrepant triples are nonedges in $K_G \setminus G$.
Conditionally on any such $(B, H)$, we claim that w.p.\ $1 - o(1)$ over $T$ the following
three assertions hold simultaneously:
\begin{enumerate}
\item $B_0 = B \setminus T$ still satisfies $d_{B_0}(v) \ge h_v$ for every vertex $v$;
\item fewer than $\theta r_{\mathrm{del}}/20$ triples of $T$ have
      $w_F(U) \notin [(1-\theta)\zeta L, (1+\theta)\zeta L]$;
\item at least $\theta |K_G|/2$ triples in $K_G \setminus G$ have
      $w_F(U) \notin [(1-\theta)\zeta L, (1+\theta)\zeta L]$.
\end{enumerate}
For item~1, two draws from $G$ share a vertex with probability at most $3AD/(|G|-1) = O(1/n)$,
so $T$ is a matching except with probability $O(r_{\mathrm{del}}^2/n) = o(1)$.
Each of the at most $n^{0.62}$ tight vertices in $B$ has degree at most $AD$ in $G$, so
$T$ avoids every tight vertex except with probability $O(r_{\mathrm{del}} n^{-0.38}) = o(1)$.
When $T$ is a matching avoiding all tight vertices, every vertex loses at most one marked
incidence and tight vertices lose none, so $B_0$ meets all floors.
For item~2, a uniform member of $T$ is a uniform edge of $G$; all but an $o(1)$ fraction
of edges of $G$ satisfy $w_G(e) = (1 \pm o(1))L \ge n^{-4}\Phi(G)$, so the conditional
form of the forward claim and Markov's inequality yield item~2.
For item~3, any nonedge with $w_G(U) < n^{-4}\Phi(G)$ satisfies
$w_F(U) \le w_G(U) = o(\zeta L)$ (as $D \le n^2$ and $\zeta \ge e^{-3\nu} = n^{-o(1)}$),
while the forward claim and Markov's inequality handle the remaining discrepant nonedges.

\paragraph{Reverse sampling with retained marks.}
Now restore the randomness of $(B, H, T)$ for fixed $m$ and $Z$, imposing \emph{neither}
the regularity and weight hypotheses \emph{nor} any discrepancy event.
If $|G| < r_{\mathrm{del}}$, abort the experiment (this cannot occur under the hypotheses).
Expose the triple record $\mathcal{R} = (F,\ H \setminus G,\ B_0)$, where
$H \setminus G$ is the set of edges of $H$ meeting $Z$ and $B_0 = B \setminus T$.
Whenever $B_0$ meets every degree floor $d_{B_0}(v) \ge h_v$, we claim that conditionally
on $\mathcal{R}$, the deleted set $T$ is \emph{exactly uniform} on the
$r_{\mathrm{del}}$-subsets of $K_G \setminus F$.
Indeed, since $B_0 \subseteq H \setminus T = F \cup (H \setminus G)$, every
$r_{\mathrm{del}}$-subset $T' \subseteq K_G \setminus F$ is disjoint from $F$,
$H \setminus G$, and $B_0$.
Reconstructing $H' = F \cup (H \setminus G) \cup T'$ and $B' = B_0 \cup S'$ for any
$(M - |B_0|)$-subset $S' \subseteq T'$ automatically satisfies $d_{B'}(v) \ge d_{B_0}(v) \ge h_v$
for every $v$.
Every admissible pair $(B', H')$ has the same prior probability, the forward selection
probability of $T'$ from $G' = F \cup T'$ is $\binom{|F| + r_{\mathrm{del}}}{r_{\mathrm{del}}}^{-1}$
(depending only on $|F|$), and each candidate $T'$ admits exactly
$\binom{r_{\mathrm{del}}}{M - |B_0|}$ mark completions $S' \subseteq T'$.
Hence the conditional mass of every $T' \subseteq K_G \setminus F$ of size
$r_{\mathrm{del}}$ is proportional to
$\binom{r_{\mathrm{del}}}{M - |B_0|} / \binom{|F| + r_{\mathrm{del}}}{r_{\mathrm{del}}}$,
independent of $T'$.

Given $\mathcal{R}$, sort $K_G \setminus F$ in nondecreasing order of $w_F$ with a fixed
tie-breaking rule.
If $|K_G \setminus F| < \theta |K_G|/2$, item~3 is impossible because
$K_G \setminus G \subseteq K_G \setminus F$.
Otherwise, for items~2 and~3 to hold simultaneously for \emph{some} (unexposed) value of
$L$, at least $\theta |K_G|/2$ triples of $K_G \setminus F$ lie outside the interval
$[(1-\theta)\zeta L, (1+\theta)\zeta L]$, so by pigeonhole either the first
$\lfloor\theta |K_G|/4\rfloor$ triples or the last $\lfloor\theta |K_G|/4\rfloor$ triples
in the sorted order lie entirely outside that interval.
Consequently, at least one of those two fixed extreme blocks (determined solely by $F$)
contains fewer than $\theta r_{\mathrm{del}}/20$ triples of $T$.
Each extreme block has expected intersection at least
$r_{\mathrm{del}}\lfloor\theta|K_G|/4\rfloor / |K_G| \ge \theta r_{\mathrm{del}}/5$ with
the uniform sample $T$, so~\eqref{eq:chernoff} bounds the probability of this alternative
by $2\exp(-c\theta r_{\mathrm{del}}) = n^{-\omega(1)}$ for an absolute constant $c > 0$.
Therefore, the unconditional probability that items~1--3 hold is $n^{-\omega(1)}$.
Dividing by the forward probability $1 - o(1)$ shows that the joint probability of the
displayed hypotheses and a $2\theta$-discrepancy is $n^{-\omega(1)}$.

A union bound over all $m \le n^3$ and $Z \in K \cup \{\varnothing\}$ multiplies by at
most $n^6 + n^3$, leaving $n^{-\omega(1)}$ for each fixed $\theta > 0$.
Applying this sequentially to $\theta = 1/j$ ($j = 11, 12, \ldots$) and choosing
thresholds $n_j$ beyond which the failure probability is at most $n^{-j}$ produces
deterministic vanishing errors uniform in $m$ and $Z$.
\end{proof}

\subsection{Changing one vertex of a triple}\label{sec:star}

\begin{lemma}[Single-vertex replacement and maximum edge weight]\label{lem:star}
In the conditional ordering of Lemma~\ref{lem:core}, for any deterministic sequence
$\delta_n = o(1)$, with probability $1 - o(1)$ the following implication holds
simultaneously for all $M \le m \le n^3$.
Writing $H = H_m$ and $D = m/n$, if
\begin{equation}\label{eq:many}
 \log\Phi(H) \ge n(\log D - 2) - \delta_n n,
\end{equation}
then
\begin{equation}\label{eq:max}
 \max_{e \in H} w_H(e) \le C_{\mathrm{star}}\,\Phi(H)/D,
\end{equation}
where $C_{\mathrm{star}} = 2\beta^{-3}$ with $\beta = a/4 = \varepsilon/800$.
\end{lemma}

\begin{proof}
Intersect the $1 - o(1)$ events of Lemmas~\ref{lem:core} and~\ref{lem:reverse} with
$a = \varepsilon/200$, $A = 60$, and the deterministic error sequences from
Lemma~\ref{lem:core}.
Consider an index $m$ satisfying~\eqref{eq:many}, a legal triple $Z \in K$ with
$w_H(Z) \ge n^{-4}\Phi(H)$, and a vertex $x \in Z$.
Relabel the three parts so that $x \in X$, and write $Z = \{x, y_0, w_0\}$ and $G = H - Z$.
By Lemma~\ref{lem:reverse} applied to $G$, all but $o(n^3)$ triples $U \in K_G$ satisfy
$w_G(U) \ge \Phi(G)/(2D)$.
By averaging over the first coordinate (taking the square root of the exceptional fraction
as a threshold) and excluding the row $y = y_0$ and column $w = w_0$, there is a
deterministic sequence $\xi_n = o(1)$ such that for all but $o(n)$ choices of
$x' \in X \setminus \{x\}$, at most $\xi_n n^2$ pairs $(y, w) \in Y \times W$ fail to
satisfy
\begin{equation}\label{eq:goodpair}
 y \ne y_0,\qquad w \ne w_0,\qquad w_G(\{x', y, w\}) \ge \Phi(G)/(2D).
\end{equation}
Call a pair $(y, w) \in Y \times W$ \emph{bad} (for $m, Z, x, x'$) if~\eqref{eq:goodpair}
fails; crucially, the set of bad pairs depends only on $H - Z$, which is determined by
$H - x$.

We claim that except on an event of probability $n^{-\omega(1)}$ under the conditional
law given $\mathcal{L}$, for every $(m, Z, x, x')$ with at most $\xi_n n^2$ bad pairs in
$H - Z$, strictly fewer than $d_H(x)/2$ triples of $H$ incident to $x$ use a bad pair.
To prove this, fix an arbitrary constant $A_0 > 0$; we show the exceptional probability is
$o(n^{-A_0})$.
First choose fixed constants $C_0 > 10$, $\ell_0 \in \mathbb{Z}$, and $s_0 \in \mathbb{Z}$
such that $C_0(\log(C_0/1.05) - 1) > A_0 + 3$, $\ell_0 > A_0 + 4$, and
$s_0 > 3(A_0 + 3)$.
Repeating the with-replacement word estimates of Lemma~\ref{lem:core} with upper cutoff
$C_0\log n$ and near-floor cutoff $h_v + \ell_0$:
\begin{itemize}
\item the FKG monotone-weighting bound gives
      $\Pr(\max_v d_B(v) > C_0\log n \mid \mathcal{L}_{\mathrm{wr}}) \le 3n(1+o(1))(1.05e/C_0)^{C_0\log n} = o(n^{-A_0})$;
\item since $\ell_0$ is fixed, $\Pr(\mathrm{Poi}(M/n) \le h_v + \ell_0) \le n^{-0.47}$
      still holds for large $n$, so each class has at most $n^{0.60}$ vertices with count
      at most $h_v + \ell_0$ outside probability
      $O(\sqrt{M})\exp(-\Omega(n^{0.60}\log n) + 7n^{0.53}) = o(n^{-A_0})$;
\item conditionally on fixed degree sequences satisfying these two bounds, cross-part
      codegrees have mean $O(\log n / n)$ and thus stay strictly below $\ell_0$ across all
      $3n^2$ pairs outside probability $O(n^2 (C'\log n / n)^{\ell_0}) = o(n^{-A_0})$, so
      only vertices with $d_B(v) \le h_v + \ell_0$ can incur deficits when $x$ is deleted;
\item for each $x$ and each of the other two classes, pairings of $x$ to vertices of count
      at most $h_v + \ell_0$ have mean $O(n^{-0.40}\log n)$, so at most $s_0$ pairings
      occur in each of the $6n$ tests outside probability
      $O(n(C'' n^{-0.40}\log n)^{s_0}) = o(n^{-A_0})$.
\end{itemize}
Conditioning on distinct triples (which holds w.p.\ $1 - o(1)$ under
$\mathcal{L}_{\mathrm{wr}}$) divides by $1 - o(1)$, so conditionally on $\mathcal{L}$,
every vertex $x$ satisfies $\sum_{v \ne x} (h_v - d_{B-x}(v))_+ \le 2s_0$ outside an
event of probability $o(n^{-A_0})$.

Now fix $m, Z, x, x'$ in advance and expose \emph{only} $(H - x, B - x)$, imposing
neither~\eqref{eq:many} nor any weight condition on $Z$.
The exposure determines $d = d_H(x) = m - |H - x|$, $b = d_B(x) = M - |B - x|$, the
deficits $\Delta_v = (h_v - d_{B-x}(v))_+$ for $v \ne x$, and the bad-pair set (since
$H - Z$ is visible in $H - x$).
Conditionally on $(H - x, B - x)$, the pairs incident to $x$ in $H$ and $B$ form a
uniform $d$-subset $S_H \subseteq Y \times W$ together with a uniform $b$-subset
$S_B \subseteq S_H$, conditioned solely on $S_B$ covering all deficits $\Delta_v$
($v \ne x$), because every admissible nested pair $(B, H)$ is equally likely and the
floor $b \ge h_x$ is already settled.
Consider any exposure of positive probability with $\sum_{v\ne x}\Delta_v \le 2s_0$ and at
most $\xi_n n^2$ bad pairs.
Since the exposure has positive probability, we deterministically have
$d \ge b \ge h_x \ge (\varepsilon/2)\log n$ for large $n$, and some feasible marked
$b$-subset $S_0$ exists; selecting $\Delta_v$ pairs of $S_0$ incident to each deficient
vertex $v \ne x$ yields a witness subset $W_0 \subseteq S_0$ of size $j \le 2s_0$ such
that every $b$-subset containing $W_0$ covers all deficits.
Before conditioning on the deficits, a uniform $b$-subset of $Y \times W$ contains $W_0$
with probability
\[
 \prod_{i=0}^{j-1}\frac{b - i}{n^2 - i} \ge n^{-2j} \ge n^{-4s_0}
\]
for large $n$ (since $b \ge h_x \sim \varepsilon\log n \gg 2s_0$).
Meanwhile, before conditioning on the deficits, the number of bad pairs in the uniform
$d$-subset $S_H$ is hypergeometric with mean at most $\xi_n d$, so by~\eqref{eq:chernoff}
the probability that at least $d/2$ pairs of $S_H$ are bad is at most $(2e\xi_n)^{d/2}$.
Dividing by $n^{-4s_0}$ bounds the conditional failure probability by
\[
 n^{4s_0}(2e\xi_n)^{d/2} = n^{-\omega(1)},
\]
since $d \ge (\varepsilon/2)\log n$ and $\xi_n = o(1)$.
Summing over at most $3n^7$ choices of $(m, Z, x, x')$ and adding the $o(n^{-A_0})$
deficit-exceedance event yields total failure probability $o(n^{-A_0})$.
Since $A_0 > 0$ was arbitrary, this proves the claimed $n^{-\omega(1)}$ bound.

Now put $Z' = (Z \setminus \{x\}) \cup \{x'\}$.
Expanding every perfect matching of $H - Z'$ according to the triple incident to $x$ gives
the exact identity
\[
 w_H(Z') = \sum_{\substack{(x, y, w) \in H \\ y \ne y_0,\, w \ne w_0}} w_G(\{x', y, w\}).
\]
On the high-probability event above, for all but $o(n)$ replacements $x' \in X \setminus \{x\}$,
strictly more than $d/2$ terms in this sum satisfy~\eqref{eq:goodpair}, so
\[
 w_H(Z') \ge \frac{d}{2} \cdot \frac{w_H(Z)}{2D} \ge \frac{a}{4}\,w_H(Z) = \beta\, w_H(Z).
\]
The same holds for replacements in $Y$ and $W$.
Suppose for contradiction that some triple $e \in H$ satisfies
$w_H(e) > 2\beta^{-3}\Phi(H)/D$.
Replacing its three coordinates successively in a fixed order preserves the lower bound
$n^{-4}\Phi(H)$ at each intermediate step (since $D \le n^2$), and yields $(1 - o(1))n^3$
distinct legal triples $U \in K$ with $w_H(U) > 2\Phi(H)/D$, contradicting
Lemma~\ref{lem:reverse} for $G = H$.
This establishes~\eqref{eq:max} with $C_{\mathrm{star}} = 2\beta^{-3}$.
\end{proof}

\subsection{Following the count down to the prescribed size}\label{sec:floors-thm}

\begin{theorem}[Perfect matching count under degree constraints]\label{thm:floors}
In the setting and notation of Lemma~\ref{lem:core}, conditionally on $\mathcal{L}$,
\[
 \log\Phi(B) \ge n\bigl(\log(M/n) - 2\bigr) - o(n)
\]
holds with probability $1 - o(1)$, uniformly over $M \in [0.48n\log n, 1.05n\log n]$ and
$(h_v)$ satisfying $h_v \sim \varepsilon\log n$ at a given uniform rate.
\end{theorem}

\begin{proof}
We bound deviations of a stopped martingale under the \emph{unconditioned} uniform
ordering of $K$; its failure probability will be small enough to divide by
$\Pr(\mathcal{L}) \ge \exp(-n^{0.55})$.

Set $\delta_n = (\log n)^{-1/4}$ and take $C_{\mathrm{star}}$ from Lemma~\ref{lem:star}.
Starting from $H_{n^3} = K$, expose the uniform ordering backwards by removing one
uniform triple $e_m$ from $H_m$ to obtain $H_{m-1}$, for $m = n^3, n^3 - 1, \ldots, M + 1$.
Stop before removing $e_m$ if either~\eqref{eq:many} or~\eqref{eq:max} fails for $H_m$.
At each active step $m$, define
\[
 r_m = \frac{w_{H_m}(e_m)}{\Phi(H_m)},
 \qquad
 U_m = r_m - \frac{n}{m},
\]
and set $U_m = 0$ at and after stopping.
Let $\mathcal{F}_m = \sigma(e_{n^3}, \ldots, e_{m+1})$ be the history of triples removed
before step $m$; both $H_m$ and the indicator that step $m$ is active are
$\mathcal{F}_m$-measurable, and use no information about the unexposed marked set $B$.
Under the unconditioned ordering, $e_m$ is uniform in $H_m$ conditionally on
$\mathcal{F}_m$, and $\sum_{e \in H_m} w_{H_m}(e) = n\Phi(H_m)$, so
$\mathbb{E}[U_m \mid \mathcal{F}_m] = 0$.
Whenever step $m$ is active, $0 \le r_m \le C_{\mathrm{star}} n / m$ (and
$C_{\mathrm{star}} \ge 1$), so $|U_m| \le b_m := C_{\mathrm{star}} n / m$, with
\[
 \sum_{m = M + 1}^{n^3} b_m^2 \le \frac{C_{\mathrm{star}}^2 n^2}{M} = O\left(\frac{n}{\log n}\right).
\]
For any conditionally centered variable $|U_m| \le b_m$ and any $u \in \mathbb{R}$,
convexity of $x \mapsto e^{ux}$ on $[-b_m, b_m]$ yields
$\mathbb{E}[e^{uU_m} \mid \mathcal{F}_m] \le \cosh(ub_m) \le \exp(u^2 b_m^2 / 2)$.
Iterating with respect to the filtration $(\mathcal{F}_m)$, optimizing in $u$, and taking
a union bound over all $j \in [M, n^3]$ shows that under the unconditioned law,
\[
 \Pr\left(\max_{M \le j \le n^3} \sum_{m = j + 1}^{n^3} U_m > \frac{\delta_n n}{3}\right)
 \le n^3 \exp\bigl(-\Omega(n\sqrt{\log n})\bigr).
\]
Dividing by $\Pr(\mathcal{L}) \ge \exp(-n^{0.55})$ from Lemma~\ref{lem:core}, this
exceptional event still has probability $o(1)$ conditionally on $\mathcal{L}$.

Work now conditionally on $\mathcal{L}$, on the $1 - o(1)$ intersection of the bounded
martingale sums and Lemma~\ref{lem:star}.
For large $n$, every active step satisfies
$r_m \le C_{\mathrm{star}} n / m \le C_{\mathrm{star}}/(0.48\log n) < 1/2$, so
$\log(1 - r_m) \ge -r_m - 2r_m^2$.
Since $\Phi(K) = (n!)^2 \ge \exp(2n\log n - 2n)$ and
$\sum_{m=j+1}^{n^3} n/m \le n\log(n^3/j)$, every visited size $j \ge M$ (including any
first putative stopping size) obeys
\begin{align*}
 \log\Phi(H_j)
 &= \log\Phi(K) + \sum_{m = j + 1}^{n^3} \log(1 - r_m) \\
 &\ge 2n\log n - 2n - \sum_{m = j + 1}^{n^3} \frac{n}{m}
      - \frac{\delta_n n}{3} - 2\sum_{m = j + 1}^{n^3} b_m^2 \\
 &\ge n\bigl(\log(j/n) - 2\bigr) - \delta_n n
\end{align*}
for large $n$.
Thus~\eqref{eq:many} holds at every visited $j$, and Lemma~\ref{lem:star} then supplies
\eqref{eq:max}, so the process never stops early.
Evaluating at $j = M$ completes the proof.
\end{proof}

\section{Joining covers by a single random identification}\label{sec:joining}

To assemble perfect matchings of a tripartite system on tails, heads, and colors into
single directed cycles, we apply a single random head-to-tail bijection $Q$ simultaneously
to all matchings.
All bijections compose from right to left.

\begin{lemma}[First-return integral~\cite{Boccara}]\label{lem:firstreturn}
Let $P, P'$ be bijections from a set of $n$ tails to a set of $n$ heads, and let $Q$ be
a uniformly random bijection from heads to tails.
Suppose $P$ and $P'$ differ on $k > 0$ tails, and let $\ell_1, \ldots, \ell_s$ be the
lengths of the nontrivial cycles of $P^{-1}P'$. Then
\[
 \Pr\bigl(QP,\ QP' \text{ are both single cycles}\bigr)
 = \frac{1}{n} \int_0^1 \prod_{i=1}^s
   \bigl((1 - x)^{\ell_i} - (-x)^{\ell_i}\bigr)\,dx.
\]
This probability is $0$ if $P$ and $P'$ have opposite signs, and is $(2 + O(1/k))/(nk)$
uniformly over all pairs with equal signs. If $k = 0$, the probability is $1/n$.
\end{lemma}

\begin{proof}
Since $QP$ is a uniform permutation of $n$ elements, it is a single cycle with probability
$1/n$ (settling $k = 0$).
Assume $k > 0$ and condition on $QP$ being a single cycle.
Let $S$ be the set of $k$ tails where $P$ and $P'$ differ.
Erasing the letters outside $S$ from the cyclic order of $QP$ yields a uniform $k$-cycle
$C$ on $S$ by relabeling symmetry.
Put $\sigma = (P^{-1}P')|_S$, a permutation of $S$ with cycle lengths $\ell_1, \ldots, \ell_s$.
Starting from any $i \in S$, the permutation $QP'$ takes its first step to
$QP'(i) = (QP)(\sigma(i))$ and thereafter follows $QP$ unchanged until its next visit to
$S$, landing at $C(\sigma(i))$.
Because $QP$ is a single cycle and $S \ne \varnothing$, $QP'$ has no cycle disjoint from
$S$, so $QP'$ is a single cycle if and only if $C\sigma$ is a single $k$-cycle.

Let $V = \{v \in \mathbb{R}^k : \sum_{i=1}^k v_i = 0\}$ be the orthogonal complement of
the constant vector $\mathbf{1}$, and for any permutation $\rho \in S_k$ write
$\chi_j(\rho)$ for the trace of the induced action of $\rho$ on $\bigwedge^j V$.
Since $\det(I - z\rho) = \prod_{\text{cycles }\ell}(1 - z^\ell)$, dividing by $1 - z$
for $\mathbf{1}$ and setting $z = 1$ yields
\[
 k\,\mathbf{1}_{\{\rho \text{ is a single cycle}\}}
 = \det(I - \rho|_V)
 = \sum_{j=0}^{k-1} (-1)^j \chi_j(\rho).
\]
Applying this to a $k$-cycle $C$ gives $\det(I - z C|_V) = 1 + z + \cdots + z^{k-1}$, so
$\chi_j(C) = (-1)^j$.

We verify directly that the average operator
$A_j = \mathbb{E}_C[C|_{\bigwedge^j V}]$ is a scalar multiple of the identity on
$\bigwedge^j V$ for every $0 \le j \le k - 1$.
This is immediate for $j = 0$.
For $1 \le j \le k - 1$, let $T$ be any linear operator on $\bigwedge^j \mathbb{R}^k$
commuting with all permutations in $S_k$.
In the standard ordered wedge basis $\{e_A : |A| = j\}$, if $|A \setminus B| \ge 2$ then
the transposition $\tau$ swapping two elements of $A \setminus B$ satisfies
$\tau(e_B) = e_B$ and $\tau(e_A) = -e_A$, whence
$T_{A,B} = \langle e_A, T\tau e_B\rangle = \langle \tau e_A, T e_B\rangle = -T_{A,B} = 0$.
On the remaining two cases $|A \setminus B| \in \{0, 1\}$, $S_k$ acts transitively on
ordered pairs $(A, B)$ with signs fixed by the ordering, so the commuting algebra on
$\bigwedge^j \mathbb{R}^k$ has dimension at most $2$.
Since $\bigwedge^j \mathbb{R}^k = \bigwedge^j V \oplus (\mathbf{1} \wedge \bigwedge^{j-1} V)$
has both summands nonzero for $1 \le j \le k - 1$, the identity $I$ and the orthogonal
projection $\Pi$ onto $\bigwedge^j V$ are linearly independent commuting operators and
therefore span this space.
Extending $A_j$ by zero on $\mathbf{1} \wedge \bigwedge^{j-1} V$ produces a commuting
operator on $\bigwedge^j \mathbb{R}^k$, so $A_j$ is scalar on $\bigwedge^j V$.

Taking traces gives $A_j = \bigl((-1)^j/\binom{k-1}{j}\bigr) I_{\bigwedge^j V}$, and hence
\[
 \Pr(C\sigma \text{ is one cycle})
 = \frac{1}{k}\sum_{j=0}^{k-1} (-1)^j \operatorname{tr}\bigl(A_j \sigma|_{\bigwedge^j V}\bigr)
 = \frac{1}{k}\sum_{j=0}^{k-1} \frac{\chi_j(\sigma)}{\binom{k-1}{j}}
 = \int_0^1 \det\bigl((1-x)I + x\sigma\bigr)\,dx,
\]
using $\int_0^1 x^j(1-x)^{k-1-j}\,dx = 1/\bigl(k\binom{k-1}{j}\bigr)$ and the fact that
$\mathbf{1}$ contributes eigenvalue $1$ to $(1-x)I + x\sigma$.
Factoring the determinant by cycles of $\sigma$ yields the stated integral, because an
$\ell$-cycle contributes $(1-x)^\ell + (-1)^{\ell-1} x^\ell = (1-x)^\ell - (-x)^\ell$.

Two $n$-cycles must have the same sign, giving $0$ when $\operatorname{sgn}(\sigma) = -1$.
For even $\sigma$, an even number of the $\ell_i$ are even, so the integrand $F(x)$
satisfies $F(1-x) = F(x)$.
For $0 \le x \le 1/2$, factoring out $(1-x)^k$ (discarding positive increments from odd
$\ell_i$ and using $\prod(1 - u_i) \ge 1 - \sum u_i$ with at most $k/2$ cycles and
$\ell_i \ge 2$) gives the lower bound
\[
 F(x) \ge (1-x)^k - \frac{k}{2} x^2 (1-x)^{k-2},
\]
whose integral on $[0, 1/2]$ is $1/k + O(k^{-2})$.
For the upper bound on $[0, 1/2]$, since $a^\ell + b^\ell \le (a^2 + b^2)^{\ell/2}$ for
$a, b \ge 0$ and $\ell \ge 2$,
\[
 F(x) \le \bigl((1-x)^2 + x^2\bigr)^{k/2} = (1 - 2x + 2x^2)^{k/2} \le e^{-kx + kx^2}.
\]
On $[0, 1/2]$ we have $kx^2 \le kx/2$, so
$e^{-kx + kx^2} - e^{-kx} \le kx^2 e^{-kx/2}$, whose integral on $[0, 1/2]$ is $O(k^{-2})$.
Integrating $e^{-kx}$ on $[0, 1/2]$ gives $1/k + O(k^{-2})$.
Doubling for $[0, 1]$ and multiplying by $1/n$ completes the proof.
\end{proof}

\begin{lemma}[Joining criterion]\label{lem:join}
Let $H$ be any three-partite triple system on $n$ tails, $n$ heads, and $n$ colors,
allowing parallel triples counted with multiplicity, and let $\Phi = \Phi(H)$ count its
perfect matchings.
For tail $i$ and head $j$, let $m_{ij}$ be the number of triples containing both, and set
\[
 d_i = \sum_j m_{ij}, \qquad \bar{D} = \frac{1}{n}\sum_i d_i, \qquad
 \gamma_i = \max_j m_{ij}, \qquad \Gamma = \Bigl(\prod_{i=1}^n \gamma_i\Bigr)^{1/n}.
\]
Assume that as $n \to \infty$,
\[
 \bar{D} \to \infty, \qquad \log\Gamma = o(\log\bar{D}), \qquad
 \log\Phi \ge (1 - o(1))n\log\bar{D}.
\]
Independently of $H$, choose a single uniform bijection $Q$ from heads to tails.
For each matching $A$, let $P_A$ send each tail to its matched head, and let $Y_{\mathrm{cyc}}$
count the matchings $A$ for which $QP_A$ is a single cycle. Then
\[
 \mathbb{E}_Q[Y_{\mathrm{cyc}}] = \frac{\Phi}{n},
 \qquad
 \mathbb{E}_Q\Bigl[\Bigl(\frac{n Y_{\mathrm{cyc}}}{\Phi} - 1\Bigr)^2\Bigr]
 = O\!\left(\frac{\log(4\Gamma) + n^{-1}\log(\bar{D}^n/\Phi)}{\log\bar{D}} + \frac{1}{n}\right)
 = o(1).
\]
In particular, $Y_{\mathrm{cyc}} = (1 + o(1))\Phi/n$ w.h.p.
\end{lemma}

\begin{proof}
The mean $\Phi/n$ follows by uniformity of $Q$.
Since $\Phi > 0$ for large $n$, every row $i$ contains at least one triple, so
$\gamma_i \ge 1$ for all $i$ and $\Gamma \ge 1$.
Fix orderings of the three parts and set $\Sigma_{\mathrm{sgn}} = \sum_A \operatorname{sgn}(P_A)$.
Let $W(z)$ be the $n \times n$ matrix with entry
$W_{ij}(z) = \sum_{c} z_c$, summed over the $m_{ij}$ triples at $(i, j)$ with
multiplicities.
Evaluating $\det W(z) \cdot \prod_{c=1}^n z_c$ at independent uniform signs
$z_c \in \{\pm 1\}$ and taking expectation extracts the coefficient of $\prod_c z_c$ in
$\det W(z)$, which equals $\Sigma_{\mathrm{sgn}}$ (any surviving monomial of degree $n$
must have every exponent odd and hence equal to $1$).
For every sign vector $z \in \{\pm 1\}^n$, the $i$-th row of $W(z)$ has squared Euclidean
norm at most $\sum_j m_{ij}^2 \le \gamma_i d_i$, so Hadamard's inequality and AM--GM yield
\[
 |\Sigma_{\mathrm{sgn}}|
 \le \prod_{i=1}^n (d_i \gamma_i)^{1/2}
 \le (\bar{D}\Gamma)^{n/2}.
\]
Thus $|\Sigma_{\mathrm{sgn}}|/\Phi \le \bar{D}^{-(1/2 - o(1))n}$, and the fraction of
ordered matching pairs $(A, A')$ with equal signs is
$\frac{1}{2}(1 + (\Sigma_{\mathrm{sgn}}/\Phi)^2) = \frac{1}{2} + o(1)$.

Next put $\alpha_0 = n^{-1}\log(\bar{D}^n/\Phi) \ge 0$ (since $\Phi \le \prod_i d_i \le \bar{D}^n$)
and $\eta = 2(\alpha_0 + \log(4\Gamma))/\log\bar{D} = o(1)$.
For a fixed matching $A$ and a prescribed set $I_0 \subseteq [n]$ of $t$ rows where $A'$
agrees with $P_A$, there are at most $\gamma_i$ choices of triple in each row $i \in I_0$
and at most $d_i$ in each row $i \notin I_0$.
Since $\gamma_i \ge 1$ for all $i$ and $(n/(n-t))^{n-t} \le e^{n/e}$ for $t < n$ (as
$-u\log u \le 1/e$ on $(0, 1]$), the number of such matchings $A'$ is at most
\[
 \Bigl(\prod_{i \in I_0} \gamma_i\Bigr) \Bigl(\frac{n\bar{D}}{n - t}\Bigr)^{n - t}
 \le \Gamma^n e^{n/e} \bar{D}^{n - t}
\]
when $t < n$, while for $t = n$ the empty product over $i \notin I_0$ directly yields
$\prod_{i=1}^n \gamma_i = \Gamma^n \le \Gamma^n e^{n/e}$.
Since $2e^{1/e} < 4$, summing over all at most $2^n$ subsets $I_0$ of size $t \ge \eta n$
bounds the fraction of ordered pairs $(A, A')$ agreeing on at least $\eta n$ tails by
\[
 \frac{(4\Gamma)^n \bar{D}^{n - \eta n}}{\Phi}
 = \exp\bigl(n(\log(4\Gamma) + \alpha_0 - \eta\log\bar{D})\bigr)
 \le 4^{-n}.
\]

In $\mathbb{E}_Q[Y_{\mathrm{cyc}}^2]/(\Phi/n)^2$, these exceptional pairs contribute at
most $n 4^{-n}$ (bounding each joint probability by the single-trial probability $1/n$).
Every remaining pair differs on at least $(1 - \eta)n$ rows; by
Lemma~\ref{lem:firstreturn} and the sign-agreement fraction, their contribution is at most
\[
 \frac{1 + O(1/n)}{1 - \eta}\bigl(1 + (\Sigma_{\mathrm{sgn}}/\Phi)^2\bigr).
\]
Subtracting $1$ yields the stated variance bound, and Chebyshev's inequality completes the
proof.
\end{proof}

\subsection{When some identifications are already fixed}\label{sec:partial}

The forced paths constructed in Section~\ref{sec:local} alter the residual degree floors
at a small set of heads and fix the bijection $J$ closing the paths.
The following lemma isolates the exact free-head symmetry that remains and establishes
uniformity over all qualifying parameter tuples.

\begin{lemma}[Partial identification]\label{lem:partial}
Let $K = X \times Y \times W$ with $|X| = |Y| = |W| = n$, and let $H$ be a uniform
$M$-subset of $K$ conditioned on integer degree lower bounds $d_H(v) \ge h_v$, where
$0.48n\log n \le M \le 1.05n\log n$ and
$|h_v - \lceil 10^{-4}\log n\rceil| \le 3$ for every $v \in X \cup Y \cup W$.
Let $J \colon Y \to X$ be a fixed bijection, and let $U_1 \subseteq Y$ be a subset with
$u = |U_1| \le n^{0.7}$ such that all heads $y \in Y \setminus U_1$ share a common lower
bound $h_y = h^*$.
Then, uniformly over all such choices of $(M, (h_v), U_1, J)$, with probability $1 - o(1)$
at least $\Phi(H)/(2n)$ perfect matchings $A$ of $H$ satisfy that $JP_A$ is a single
cycle.
In particular, with probability $1 - o(1)$ uniformly in $(M, (h_v), U_1, J)$, the number
of such matchings is at least
\[
 \exp\bigl(n(\log(M/n) - 2) - o(n)\bigr).
\]
\end{lemma}

\begin{proof}
For each integer $n$, there are only finitely many valid tuples $(M, (h_v), U_1, J)$
meeting the hypotheses, so the maximum failure probability over all valid tuples is
attained by a deterministic sequence of worst-case tuples $(M^{(n)}, (h_v^{(n)}), U_1^{(n)}, J^{(n)})$.
It therefore suffices to prove the $1 - o(1)$ bound for an arbitrary fixed deterministic
sequence of valid tuples (which automatically satisfies $h_v \sim 10^{-4}\log n$
uniformly in $v$).

Use $J$ to identify $Y$ with $X$, and set $U_2 = J(U_1) \subseteq X$ ($|U_2| = u$) and
$R = X \setminus U_2$ ($|R| = r = n - u$).
We first prove that w.h.p.\ \emph{no} perfect matching $A$ of $H$ produces a permutation
$P = JP_A$ having a cycle contained entirely in $U_2$.
Work in the with-replacement coordinate-word model from the proof of Lemma~\ref{lem:core},
conditioned on fixed degree sequences satisfying $\max_v d_H(v) \le 10\log n$ (which holds
w.p.\ $1 - o(1)$ under $\mathcal{L}_{\mathrm{wr}}$).
Expose the tail word.
For any ordered sequence $(x_1, \ldots, x_j)$ of $j$ distinct vertices of $U_2$
($1 \le j \le u$) forming a putative directed cycle $x_1 \to x_2 \to \cdots \to x_j \to x_1$,
there are at most $(10\log n)^j$ choices of distinct positions $(p_1, \ldots, p_j)$ in the
tail word hosting $x_1, \ldots, x_j$.
Conditionally on the tail word, the head word is a uniform permutation of its multiset;
the probability that position $p_i$ carries $x_{i+1}$ (indices modulo $j$) for all
$1 \le i \le j$ is at most $(10\log n)^j / (M)_j$, where $(M)_j = M(M-1)\cdots(M-j+1)$.
Since $j \le u \le n^{0.7} = o(M)$ and $M \ge 0.48n\log n$, we have
$M - j + 1 \ge 0.47n\log n$ for all $j \le u$ and large $n$.
Summing over all $1 \le j \le u$ and at most $u^j$ sequences gives expected cycle count
at most
\[
 \sum_{j=1}^u \frac{u^j (10\log n)^{2j}}{(M)_j}
 \le \sum_{j=1}^u \left(\frac{C_1 u \log n}{n}\right)^j
 \le \sum_{j=1}^u \bigl(C_1 n^{-0.3}\log n\bigr)^j = o(1)
\]
for an absolute constant $C_1$.
Conditioning on distinct triples (which holds w.p.\ $1 - o(1)$ under
$\mathcal{L}_{\mathrm{wr}}$) transfers this bound to $H$.

Now fix a realization of $H$ on the $1 - o(1)$ event where: (i)~no matching has a cycle
confined to $U_2$, (ii)~$\Phi_* = \Phi(H) \ge \exp(n(\log(M/n) - 2) - \delta_n n) \ge (\log n)^{(1-o(1))n}$
(by Theorem~\ref{thm:floors}), and (iii)~$\max_v d_H(v) \le 10\log n$ and
$\max_{u'\ne v'} d_H(u', v') \le 3$ (from the proof of Lemma~\ref{lem:core}).
For any permutation $P = JP_A$ with no cycle confined to $U_2$, define its projection
$\bar{P}$ on $R$ by erasing the letters of $U_2$ from each cycle of $P$ (equivalently,
$\bar{P}(x)$ is the first return to $R$ along the iterates $P(x), P^2(x), \ldots$).
Because every cycle of $P$ meets $R$, $\bar{P}$ is a bijection on $R$ with the exact same
number of cycles as $P$, and hence $\operatorname{sgn}(\bar{P}) = (-1)^u \operatorname{sgn}(P)$.
Let $Q$ be a uniformly random permutation of $X$ that fixes $U_2$ pointwise and permutes
$R$ uniformly.
Since $Q$ acts as the identity on $U_2$ and maps $R$ to $R$, a cycle of $QP$ confined to
$U_2$ would already be a cycle of $P$ confined to $U_2$, which is impossible; moreover,
along any first-return path $x \to u_1 \to \cdots \to u_t \to y$ ($u_i \in U_2, y \in R$),
$QP$ leaves the intermediate steps in $U_2$ untouched and alters only the final landing
from $y$ to $Q(y)$.
Hence $\overline{QP} = Q\bar{P}$, and $QP$ is a single cycle on $X$ if and only if
$Q\bar{P}$ is a single cycle on $R$.

Since $\max_v d_H(v) \le 10\log n$, $\max_{u'\ne v'} d_H(u',v') \le 3$, and
$\Phi_* \ge (\log n)^{(1-o(1))n}$, the determinant and agreement bounds in the proof of
Lemma~\ref{lem:join} apply to the full maps $\{P_A\}$ with $\Gamma \le 3$ and
$\bar{D} \le 10\log n$: the equal-sign fraction is $\frac{1}{2} + o(1)$, and outside a
fraction at most $4^{-n}$ of ordered pairs $(A, A')$, the full maps $P_A, P_{A'}$ agree on
at most $\eta n = o(n)$ tails.
Projection preserves sign agreement (using the head ordering transported from $X$ via $J$,
so $\operatorname{sgn}(\bar{P}_A) = (-1)^u \operatorname{sgn}(JP_A) = (-1)^u \operatorname{sgn}(P_A)$;
any fixed change of head ordering contributes a common sign factor that cancels across pairs).
For any two maps $P, P'$, a new agreement $\bar{P}(x) = \bar{P}'(x)$ at $x \in R$ with
$P(x) \ne P'(x)$ can arise only if $P(x) \in U_2$ or $P'(x) \in U_2$; since $P$ and $P'$
are bijections, at most $2u$ elements of $R$ can satisfy this.
Hence every nonexceptional projected pair $(\bar{P}_A, \bar{P}_{A'})$ differs on at least
$r - \eta n - 2u = r - o(r)$ elements of $R$.

Let $Y$ count matchings $A$ for which $QJP_A$ is a single cycle (equivalently,
$Q\bar{P}_A$ is a single cycle on $R$).
Then $\mathbb{E}_Q[Y] = \Phi_*/r$.
By Lemma~\ref{lem:firstreturn} on $R$ (note that any pair with $\bar{P}_A = \bar{P}_{A'}$
agrees on all $r - 2u > \eta n$ unshifted rows and is already in the $4^{-n}$ exceptional
fraction),
\[
 \frac{\mathbb{E}_Q[Y^2]}{(\Phi_*/r)^2}
 \le r 4^{-n} + \left(\frac{1}{2} + o(1)\right)\frac{(2 + o(1))r}{r - \eta n - 2u}
 = 1 + o(1).
\]
By Chebyshev's inequality, $Y \ge \Phi_*/(2r) \ge \Phi_*/(2n)$ holds with probability
$1 - o(1)$ over $Q$, and therefore jointly over $(H, Q)$.

Finally, let $\mathcal{E}(H, J)$ denote the event that $H$ has at least $\Phi(H)/(2n)$
perfect matchings $A$ with $JP_A$ a single cycle.
For every fixed permutation $Q$ of $X$ fixing $U_2$, let $\pi_Q = J^{-1}QJ$ be the
corresponding permutation of $Y$ fixing $U_1$, and let $\pi_Q(H)$ be the triple system
obtained by relabeling each head $y$ as $\pi_Q(y)$.
Because all heads in $Y \setminus U_1$ share the common lower bound $h^*$, the law of $H$
is invariant under $\pi_Q$: $\pi_Q(H) \stackrel{d}{=} H$.
Moreover, $A \mapsto \pi_Q(A)$ is a bijection of matchings with
$JP_{\pi_Q(A)} = J\pi_Q P_A = QJP_A$, so $\mathcal{E}(\pi_Q(H), J) = \mathcal{E}(H, QJ)$.
Taking expectations and averaging over $Q$ yields
\[
 \Pr_H\bigl(\mathcal{E}(H, J)\bigr)
 = \mathbb{E}_Q\bigl[\Pr_H\bigl(\mathcal{E}(H, QJ)\bigr)\bigr]
 = \Pr_{H, Q}\bigl(\mathcal{E}(H, QJ)\bigr)
 = 1 - o(1).
\]
The factor $1/(2n) = \exp(-O(\log n))$ is absorbed into $\exp(-o(n))$.
\end{proof}

\section{Comparing processes at the stopping time and across palettes}\label{sec:transfer}

Couple the discrete simple process with continuous time by giving each unordered pair
$e \in \binom{[n]}{2}$ an independent uniform arrival time in $[0, 1]$ and an independent
uniform color in $[q]$; sorting pairs by arrival time produces the exact discrete process
$G_0, \ldots, G_N$ almost surely.
We compare this \emph{simple process} with the \emph{Poisson process}, in which each
unordered pair $e \in \binom{[n]}{2}$ has an independent rate-$1$ Poisson stream of
arrivals, each arrival receiving an independent uniform color in $[q]$.
Parallel copies in the Poisson process count separately toward vertex degrees and toward
rainbow Hamilton cycle counts. Neither process contains loops.

Write $\sigma_2$ and $\sigma_c$ for the continuous arrival times at which minimum degree
reaches two and the number of distinct colors reaches $n$, respectively (using $\infty$
if unmet).
Set
\[
 q_0 = n + \lfloor\sqrt{n}\rfloor, \qquad
 p_0 = \frac{0.98\log n}{n}, \qquad
 T = \frac{4\log n}{n}, \qquad
 S = \min\bigl\{T,\, \max\{\sigma_2, \sigma_c\}\bigr\}.
\]
The graph at time $t$ includes arrivals at time $t$.
Let $X$ count the undirected rainbow Hamilton cycles present at the capped time $S$.
Comparing at $S$ confines the hybrid swap to arrivals in $[0, T]$.
Crucially, adding a copy of an edge can advance the stopping time $S$ and thereby remove
later edges that formed a cycle; the next lemma bounds this stopping-time movement
explicitly.

\begin{lemma}[Comparison at the capped stopping time]\label{lem:cap}
Uniformly over all integers $n \le q \le q_0$, in both the simple and Poisson processes,
\[
 \Pr\bigl(p_0 < \max\{\sigma_2, \sigma_c\} \le T\bigr) = 1 - o(1).
\]
Moreover, for $F_L(x) = \min\{1, x/L\}$ with any deterministic $L > 0$,
\[
 \mathbb{E}_{\mathrm{simple}}\bigl[F_L(X)\bigr]
 \ge \mathbb{E}_{\mathrm{Poisson}}\bigl[F_L(X)\bigr] - o(1),
\]
uniformly in $L > 0$ and $n \le q \le q_0$.
\end{lemma}

\begin{proof}
Consider any hybrid process in which each unordered pair independently follows either its
simple law or its Poisson law, allowing one designated pair to be omitted entirely.
At any time $p \in \{p_0, T\}$, the probability that a specified color has not appeared is
at most $\exp(-(N - 1)p/q)$ (multiplying $1 - p/q \le e^{-p/q}$ or $e^{-p/q}$ over all
at least $N - 1$ active pairs).
The degree of any vertex dominates $\mathrm{Bin}(n - 2, 1 - e^{-p})$ (counting only
distinct neighbors), so the probability of degree below $2$ is at most
$(1 + O(np))e^{-(n - 3)p}$.
At $p = T = 4\log n / n$, $(N - 1)T/q = (2 - o(1))\log n$ and $(n - 3)T = (4 - o(1))\log n$,
so a union bound over all $q \le q_0$ colors and $n$ vertices gives
$\Pr(\max\{\sigma_2, \sigma_c\} > T) = o(1)$.

At $p = p_0 = 0.98\log n / n$, let $I$ count isolated vertices.
Each active pair is absent up to $p_0$ with probability $1 - p_0$ or $e^{-p_0}$, so
$\mathbb{E}[I] = (1 + o(1))n^{0.02}$ (as $np_0^2 = o(1)$).
Two distinct vertices share at most one pair, so their joint isolation probability is at
most the product of their marginals divided by $1 - p_0$.
Chebyshev's inequality gives
\[
 \Pr(I = 0) \le \frac{\operatorname{Var}(I)}{(\mathbb{E}[I])^2}
 \le \frac{1}{\mathbb{E}[I]} + \frac{p_0}{1 - p_0} = O(n^{-0.02}),
\]
which implies $\Pr(\sigma_2 \le p_0) = O(n^{-0.02})$.
All bounds above are uniform over the hybrid law, the omitted pair, and $n \le q \le q_0$.

Now replace the pair streams one pair $e \in \binom{[n]}{2}$ at a time from Poisson to
simple, holding all other pairs fixed.
A \emph{mark} $a = (t_a, c_a)$ on $e$ consists of a uniform time $t_a \in [0, T]$ and an
independent uniform color $c_a \in [q]$.
Up to time $T$, the simple law on $e$ places one mark with probability $T$ and none with
probability $1 - T$, while the Poisson law places a $\mathrm{Poi}(T)$ number of i.i.d.\
marks.
For any finite list $V$ of marks on $e$, write $S(V)$ for the resulting capped stopping
time, $f(V) = F_L(X(V))$, and $s_- = S(\varnothing)$.
Call a mark $a$ \emph{exceptional} if $S(\{a\}) < s_-$, and let $\alpha$ be the
conditional probability (given the other streams) that a fresh mark $a$ is exceptional.

Adding marks can only increase degrees and colors, so $S(V) \le s_-$.
Hence $X(V)$ is bounded above by the cycle count $X_{s_-}(V)$ at the \emph{fixed} time
$s_-$.
Because a Hamilton cycle uses at most one copy of $e$, we have
$X_{s_-}(V) = x_0 + \sum_{a \in V} w(a)$ with $x_0 = X(\varnothing)$ and $w(a) \ge 0$.
Since $F_L$ is nondecreasing and concave on $[0, \infty)$,
\[
 f(V) \le F_L\Bigl(x_0 + \sum_{a \in V} w(a)\Bigr)
 \le f(\varnothing) + \sum_{a \in V} \bigl(F_L(x_0 + w(a)) - f(\varnothing)\bigr).
\]
If $a$ is nonexceptional then $S(\{a\}) = s_-$, so $F_L(x_0 + w(a)) = f(\{a\})$ exactly;
if $a$ is exceptional then $F_L(x_0 + w(a)) - f(\{a\}) \le 1$ since $0 \le F_L \le 1$.
For $|V| \in \{0, 1\}$, $f(V) = f(\varnothing) + \sum_{a \in V}(f(\{a\}) - f(\varnothing))$
holds with equality.
Therefore, for every finite list $V$,
\[
 f(V) \le f(\varnothing) + \sum_{a \in V}\bigl(f(\{a\}) - f(\varnothing)\bigr)
 + \mathbf{1}_{\{|V| \ge 2\}}\sum_{a \in V}\mathbf{1}_{\{a \text{ exceptional}\}}.
\]
Taking expectations over $V$ under the Poisson law, the first two terms give
$f(\varnothing) + T(\mathbb{E}_a[f(\{a\})] - f(\varnothing)) = \mathbb{E}_{\mathrm{simple}}[f(V)]$,
while the last term has expectation
$\sum_{r \ge 2} e^{-T}\frac{T^r}{r!}\, r\alpha = T(1 - e^{-T})\alpha \le T^2\alpha$.

To bound $\mathbb{E}[\alpha]$, observe that if (i)~$s_- > p_0$, (ii)~both endpoints of $e$
already have degree at least $2$ at time $p_0$ without $e$, and (iii)~the color $c_a$ has
already appeared by time $p_0$ without $e$, then adding $a$ does not alter either
stopping test at any time $t \ge p_0$; since at least one test still fails at $p_0$
without $e$ (hence also with $a$ for every $t \le p_0$), we have $S(\{a\}) = s_-$, so $a$
is not exceptional.
By the hybrid window bounds at $p_0$ with $e$ omitted,
\begin{align*}
 \mathbb{E}[\alpha]
 &\le O(n^{-0.02}) + 2\cdot O(\log n)e^{-(n-3)p_0} + e^{-(N-1)p_0/q} \\
 &= O(n^{-0.02}) + n^{-0.98 + o(1)} + n^{-0.49 + o(1)}
 = O(n^{-0.02}).
\end{align*}
Summing $T^2\mathbb{E}[\alpha]$ over all $N = \binom{n}{2}$ pair swaps incurs a total
error of at most $N T^2 \mathbb{E}[\alpha] = O((\log n)^2 n^{-0.02}) = o(1)$, independent
of $L$ and uniform for $n \le q \le q_0$.
\end{proof}

\begin{lemma}[Reduction to $n \le q \le q_0$]\label{lem:large}
In the simple undirected process, uniformly over all integers $q \ge q_0 = n + \lfloor\sqrt{n}\rfloor$,
we have $\sigma_c < \sigma_2$ w.h.p.
Moreover, if $\Pr_{q_0}(\text{rainbow Hamilton cycle at }\sigma_2) = 1 - o(1)$, then the
same holds uniformly for all integers $q \ge q_0$.
\end{lemma}

\begin{proof}
First take $q = q_0$ and set $p^\dagger = (\log n + \frac{1}{2}\log\log n)/n$.
At time $p^\dagger$, the expected number of missing colors is
\[
 q_0\bigl(1 - p^\dagger/q_0\bigr)^N
 = (1 + o(1))\sqrt{n}\,(\log n)^{-1/4},
\]
because $N p^\dagger / q_0 = \frac{1}{2}\log n + \frac{1}{4}\log\log n + O(n^{-1/2}\log n)$.
By Markov's inequality, w.h.p.\ at most $\lfloor\sqrt{n}\rfloor = q_0 - n$ colors are
missing at $p^\dagger$, so at least $n$ colors have appeared and $\sigma_c \le p^\dagger$.

Let $Z_1$ count vertices of degree $1$ at time $p = p^\dagger$.
Then $\mathbb{E}[Z_1] = n(n-1)p(1-p)^{n-2} \sim \sqrt{\log n}$.
For two distinct vertices, let $b_i = \Pr(\mathrm{Bin}(n-2, p) = i)$ for $i \in \{0, 1\}$.
Conditionally on their shared pair, the remaining incident edge sets are independent, so
the covariance of their degree-$1$ indicators equals
\[
 (1 - p)b_1^2 + p b_0^2 - \bigl((1 - p)b_1 + p b_0\bigr)^2 = p(1 - p)(b_1 - b_0)^2.
\]
Since $b_0/b_1 = (1-p)/((n-2)p) = o(1)$ and the marginal probability is at least $(1-p)b_1$,
summing over pairs gives $\operatorname{Var}(Z_1) \le \mathbb{E}[Z_1] + O(p)(\mathbb{E}[Z_1])^2$.
Chebyshev's inequality yields $\Pr(Z_1 = 0) = o(1)$, so w.h.p.\ $\sigma_c \le p^\dagger < \sigma_2$
at $q = q_0$.

Now fix any uncolored graph $G$ and color its edges independently according to an
arbitrary probability vector $\mathbf{p} = (p_1, \ldots, p_q)$.
We claim that both $\Pr(\ge n \text{ distinct colors})$ and
$\Pr(G \text{ has a rainbow Hamilton cycle})$ increase weakly when any two entries
$p_1, p_2$ are replaced by their average $(s/2, s/2)$, where $s = p_1 + p_2$.
The case $s = 0$ is trivial, so assume $s > 0$.
Expose the set $U$ of edges assigned to $\{1, 2\}$ and the exact color in $\{3, \ldots, q\}$
of every edge outside $U$.
Conditionally on this exposure, the edges in $U$ receive independent colors in $\{1, 2\}$
with probabilities $x = p_1/s$ and $1 - x = p_2/s$.
For color coverage, the only nonconstant case occurs when exactly $n - 2$ colors appear
outside $U$ and $r = |U| \ge 2$, in which case coverage requires both colors $1$ and $2$
to appear on $U$; its probability $1 - x^r - (1-x)^r$ is maximized at $x = 1/2$.
For rainbow Hamiltonicity, discard every Hamilton cycle of $G$ that has a repeated
resolved color outside $U$ or uses at least $3$ edges of $U$ (which can never be rainbow).
If any surviving cycle uses at most $1$ edge of $U$, it is automatically rainbow
(probability $1$).
Otherwise, every surviving cycle uses exactly $2$ edges of $U$.
Form the auxiliary graph $H_U$ on vertex set $U$ joining two edges whenever some surviving
cycle uses both.
No surviving cycle is rainbow precisely when every connected component $C$ of $H_U$ is
monochromatic, an event of probability
\[
 \prod_{C}\bigl(x^{|C|} + (1 - x)^{|C|}\bigr).
\]
Each factor $x^{|C|} + (1 - x)^{|C|}$ is positive, symmetric about $1/2$, and convex on
$[0, 1]$, so every factor (and hence the product) is minimized at $x = 1/2$.

For any $q \ge q_0$, pad the uniform vector on $[q_0]$ with $q - q_0$ zeros.
Repeatedly averaging a largest and smallest entry lowers the sum of squares by half the
squared range and therefore converges to the uniform vector on $[q]$.
Since both probabilities are polynomials in $\mathbf{p}$, both increase weakly from $q_0$
to $q$.
Applying the coverage inequality to $G$ at $p^\dagger$ yields
$\sup_{q \ge q_0} \Pr_q(\sigma_c > p^\dagger) \le \Pr_{q_0}(\sigma_c > p^\dagger) = o(1)$,
which together with $\Pr(\sigma_2 \le p^\dagger) = o(1)$ proves $\sigma_c < \sigma_2$
uniformly for $q \ge q_0$.
Because the uncolored graph at $\sigma_2$ does not depend on the edge colors, applying
the Hamiltonicity inequality conditionally on $G(\sigma_2)$ proves the second assertion.
\end{proof}

\begin{lemma}[Monotonicity of the Laplace transform in $q$]\label{lem:lap}
For any fixed uncolored graph $G$, let $X_q$ be its number of rainbow Hamilton cycles
under independent uniform edge colors in $[q]$.
For every $0 < z < 1$, $\mathbb{E}[z^{X_q}]$ is nonincreasing in $q$.
\end{lemma}

\begin{proof}
Apply the two-color exposure from Lemma~\ref{lem:large} to an arbitrary color distribution
$\mathbf{p}$.
Let $u_0$ be the number of surviving Hamilton cycles using at most $1$ edge of $U$, and
for each pair $\{i, j\} \subseteq U$ let $m_{ij}$ be the number of surviving Hamilton
cycles whose intersection with $U$ is $\{i, j\}$.
Writing $\xi_i \in \{1, 2\}$ for the unresolved color at $i \in U$, we have
$X = u_0 + \sum_{i < j} m_{ij}\mathbf{1}_{\{\xi_i \ne \xi_j\}}$, and hence
\[
 z^{X} = z^{u_0} \prod_{i < j}
 \Bigl(z^{m_{ij}} + (1 - z^{m_{ij}})\mathbf{1}_{\{\xi_i = \xi_j\}}\Bigr).
\]
Since $0 < z < 1$, every factor has nonnegative coefficients.
Expanding the product expresses $\mathbb{E}[z^X \mid \text{exposure}]$ as a nonnegative
linear combination of probabilities of the form $\Pr(\xi_i = \xi_j \text{ for all } \{i,j\} \in E)$,
each of which equals $\prod_C (x^{|C|} + (1-x)^{|C|})$ over the components $C$ of $(U, E)$
and is therefore minimized at $x = 1/2$.
Padding with zeros and taking the limit of max--min averaging shows that
$\mathbb{E}[z^{X_q}]$ is nonincreasing in $q$.
\end{proof}

\section{Local structure and forced paths}\label{sec:local}

Throughout Sections~\ref{sec:local} and~\ref{sec:finish}, we work in the Poisson process
with $n \le q \le q_0 = n + \lfloor\sqrt{n}\rfloor$ and write $\Delta = q - n \in [0, \lfloor\sqrt{n}\rfloor]$.
Give each undirected Poisson copy an independent fair orientation, and add at each vertex
an independent rate-$1/2$ Poisson stream of loops, each colored independently and uniformly
from $[q]$.
Loops never enter the stopping tests $\sigma_2, \sigma_c$ and are never used in forced
paths or Hamilton cycles.
By Poisson splitting, the oriented streams at the $n^2 q$ ordered triples
$(i, j, c) \in [n] \times [n] \times [q]$ are independent and identically distributed,
each of rate $1/(2q)$.
Call a single arrival in $[0, T]$ a \emph{point}, and call a point \emph{early} if its
arrival time lies in $[0, p_*]$, where
\[
 p_* = \frac{2}{n}\left(\log\frac{n}{\Delta + 1} - \sqrt{\log n}\right).
\]
For all large $n$ and $0 \le \Delta \le \lfloor\sqrt{n}\rfloor$, we have
$p_0 \le p_* < T$ and $np_*/2 = (1 + o(1))\ell_q \in [(0.49 - o(1))\log n, \log n]$
uniformly in $q$.

Treat graph vertices $[n]$ and colors $[q]$ as disjoint sets of \emph{sites}.
Form the bipartite \emph{incidence multigraph} on points (up to time $T$) versus sites,
joining each point $(i, j, c)$ to its tail $i$, its head $j$, and its color $c$ (so a
loop $(v, v, c)$ creates two parallel incidences at $v$).
All distances in this section are measured in this incidence multigraph.
Set $h = \lceil 10^{-4}\log n\rceil$.
Define the set $\mathcal{C}$ of \emph{centers} to consist of:
\begin{itemize}
\item every vertex with fewer than $h$ early tails \emph{or} fewer than $h$ early heads
      (counting each loop in both directions), and
\item every color with fewer than $h$ early points (including loops).
\end{itemize}

\begin{lemma}[Local structure around centers]\label{lem:local}
Uniformly over all integers $n \le q \le q_0$, with probability $1 - o(1)$ the following
all hold:
\begin{enumerate}
\item $|\mathcal{C}| \le n^{0.56}$, strictly more than $\Delta = q - n$ colors have no
      early point, every site has at most $30\log n$ nonloop incidences through $T$, and
      every site is incident to at most one loop point through $T$.
\item The ball of radius $50$ about every center in the incidence multigraph is acyclic,
      counting parallel incidences as a cycle of length $2$.
\item Joining two distinct centers whenever their distance is at most $12$ produces a
      graph whose connected components all have size at most $2$.
      Moreover, every vertex with fewer than $h$ early nonloop copies lies at distance
      strictly greater than $12$ from every other center.
\end{enumerate}
\end{lemma}

\begin{proof}
We first bound the probability that a fixed tuple of distinct sites simultaneously
satisfies center tests (or the stronger test of having fewer than $h$ early nonloop
copies at a vertex).
At each ordinary center vertex, fix one direction (tail or head) as a witness (factor of
$2$ per vertex).
For each specified site, restrict attention to early nonloop points contributing to its
test that avoid all other specified sites.
These restricted cell sets are pairwise disjoint (each vertex test fixes its own vertex
and forbids all other specified vertices and colors; each color test fixes its own color
and forbids all specified vertices).
The unrestricted means are $np_*/2$ for one direction at a vertex, $n^2 p_*/(2q)$ for a
color, and $(n - 1)p_*$ for both nonloop directions at a vertex.
Since $n/q \ge 1 - n^{-1/2}$ and removing loops plus $O(1)$ forbidden sites changes each
mean by $O(\log n / n)$, the restricted Poisson means are at least $(0.49 - o(1))\log n$
for each ordinary center test and at least $(0.98 - o(1))\log n$ for the stronger vertex
test.
By~\eqref{eq:chernoff}, since $0.49 - \varepsilon - \varepsilon\log(0.49/\varepsilon) > 0.48$
and $0.98 - \varepsilon - \varepsilon\log(0.98/\varepsilon) > 0.97$, the independent
restricted test probabilities are at most $n^{-0.48}$ and $n^{-0.97}$, respectively, for
all large $n$.

In particular $\mathbb{E}|\mathcal{C}| = O(n^{0.52})$, so Markov's inequality gives
$|\mathcal{C}| \le n^{0.56}$ w.h.p.
The number of colors with no early point (even counting loops) is binomial with mean
\[
 q\exp\left(-\frac{n^2 p_*}{2q}\right)
 \ge n\exp\left(-\frac{np_*}{2}\right)
 = (\Delta + 1)\exp(\sqrt{\log n}),
\]
since $n/q \le 1$.
By~\eqref{eq:chernoff}, this exceeds $\Delta$ with probability
$1 - \exp(-\Omega(e^{\sqrt{\log n}})) = 1 - o(1)$ uniformly in $\Delta$, which also
implies $\sigma_c > p_*$ and hence $S > p_*$.
The number of loop points through $T$ has Poisson mean $T/2$ at a vertex and $nT/(2q)$ at
a color, so a union bound over all sites shows that the probability of any site seeing
two or more loops is $O(n T^2) = O((\log n)^2 / n) = o(1)$.
Each site has Poisson nonloop count of mean at most $4\log n$, so by~\eqref{eq:chernoff}
all sites have at most $30\log n$ nonloop incidences w.h.p. This proves item~1.

To bound finite incidence patterns containing prescribed centers, consider any fixed
connected incidence template with $r$ distinct point nodes (each carrying all three of its
incidences) and $s$ distinct site nodes.
There are $O(n^s)$ injective assignments of sites and a bounded number of role choices.
For a fixed assignment, let $b_k$ be the number of template point nodes mapped to cell $k$
($\sum_k b_k = r$).
In a cell with Poisson count $Z_k$ of mean $\lambda = T/(2q)$ on $[0, T]$ (with i.i.d.\
uniform arrival times given $Z_k$), any bounded event indicator $f$ satisfies the exact
factorial-moment identity
\[
 \mathbb{E}\bigl[(Z_k)_{b_k} f(Z_k)\bigr] = \lambda^{b_k}\,\mathbb{E}\bigl[f(Z_k + b_k)\bigr],
\]
where adding $b_k$ points inserts $b_k$ independent uniform arrival times on $[0, T]$.
Because low-count tests are decreasing in the point configuration, inserting points can
only reduce $\mathbb{E}[f]$.
Multiplying across independent cells, the expected number of realizations of a template
with $a_0$ ordinary center tests and $b_0$ stronger vertex tests at distinct sites is at
most
\[
 O\bigl(n^s (T/(2q))^r n^{-0.48 a_0 - 0.97 b_0}\bigr)
 = O\bigl(n^{s - 2r - 0.48 a_0 - 0.97 b_0} (\log n)^r\bigr).
\]
In the template, there are $r + s$ vertices and exactly $3r$ incidence edges.
Connectivity yields $3r \ge r + s - 1$ (so $s - 2r \le 1$), while a cycle (including a
length-$2$ cycle from a loop or a length-$4$ cycle from two distinct points sharing two
sites) yields $3r \ge r + s$ (so $s - 2r \le 0$).

A cycle in the radius-$50$ ball about a center yields a connected cyclic witness with
$a_0 = 1$ and $r \le 101$ points (take one edge outside a breadth-first tree of the ball,
its tree paths to the center, and complete each point to all three incidences); each of
the finitely many types has expectation $O(n^{-0.48}(\log n)^{101}) = o(1)$.
A component of at least three centers yields a connected witness of bounded size with
$a_0 = 3$, giving $s - 2r - 3(0.48) \le 1 - 1.44 = -0.44 < 0$.
A path of length at most $12$ from a vertex passing the stronger test to a distinct center
yields a connected witness with $a_0 = 1, b_0 = 1$, giving
$s - 2r - 0.48 - 0.97 \le 1 - 1.45 = -0.45 < 0$.
Summing over the finitely many templates proves items~2 and~3.
\end{proof}

\subsection{Revealed center information and forced paths}\label{sec:paths}

Reveal the center set $\mathcal{C}$ and all points incident to $\mathcal{C}$ through $T$,
including their arrival times, colors, and original orientations.
Using \emph{only} this revealed information, define a proxy stopping time $\widehat{S}$ as
the earliest time $t \in [p_*, T]$ at which:
\begin{enumerate}
\item every center vertex in $\mathcal{C}$ has at least two nonloop copies by time $t$, and
\item $(q - |\mathcal{C}_{\mathrm{col}}|) + |\{c \in \mathcal{C}_{\mathrm{col}} : c \text{ has a nonloop copy by } t\}| \ge n$,
      where $\mathcal{C}_{\mathrm{col}}$ is the set of center colors.
\end{enumerate}
Report failure if no such $t \in [p_*, T]$ exists.
On the $1 - o(1)$ events of Lemmas~\ref{lem:cap} and~\ref{lem:local}, we have
$p_* < S \le T$, every noncenter vertex already has at least $2h - 2 \ge 2$ nonloop
incidences by $p_*$, and every noncenter color already has at least $h - 1 \ge 1$ nonloop
point by $p_*$ (using at most one loop per site).
Hence $\widehat{S} = S$ holds w.h.p.

On the same events, more than $\Delta = q - n$ colors have no early point and therefore
belong to $\mathcal{C}_{\mathrm{col}}$, so $q - |\mathcal{C}_{\mathrm{col}}| < n$.
Using only the revealed record, if $\widehat{S}$ is undefined or
$q - |\mathcal{C}_{\mathrm{col}}| > n$, report failure; otherwise, \emph{keep} all
$q - |\mathcal{C}_{\mathrm{col}}|$ noncenter colors together with the first
$n - (q - |\mathcal{C}_{\mathrm{col}}|)$ center colors seen on nonloop copies through
$\widehat{S}$ (breaking ties by a fixed order), reporting failure if fewer than that many
such center colors exist, and \emph{discard} the remaining $\Delta$ center colors.

\begin{lemma}[Forced paths covering all centers]\label{lem:paths}
Uniformly for $n \le q \le q_0$, with probability $1 - o(1)$ the revealed center record
determines a family of vertex-disjoint paths of nonloop copies arriving by $\widehat{S}$
with the following properties:
\begin{enumerate}
\item Every chosen copy is incident to at least one center. The chosen copies carry
      pairwise distinct kept colors, every kept center color occurs, and every center
      vertex has degree $2$ in the union of the paths.
\item Orient each path consistently (reversing original orientations where needed).
      If $f$ copies are chosen, delete their $f$ tails, their $f$ heads, and their $f$
      colors, as well as all $\Delta$ discarded colors. Each remaining coordinate class
      has size $k = n - f$, where $f \le 2|\mathcal{C}|$.
\item In the array of early points with their \emph{original} orientations, erase every
      point having at least one deleted coordinate. Each surviving coordinate loses at
      most $2$ early incidences, and the total number of erased early points (hence the
      number of surviving heads losing any incidence) is $O(n^{0.56}\log n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first define a total measurable selection rule using \emph{only} the revealed center
record.
If $\widehat{S}$ is undefined, $q - |\mathcal{C}_{\mathrm{col}}| > n$, or the color
selection above reports failure, report failure.
Otherwise, call a revealed center-incident copy \emph{eligible} if it is a nonloop copy
with arrival time at most $\widehat{S}$.
Among all subsets of eligible copies whose underlying graph is a linear forest
(vertex-disjoint union of paths) and that satisfy item~1, select the lexicographically
first subset in a fixed deterministic ordering of the eligible copies, take its nonempty
path components, and orient each path from its smaller-labeled endpoint to its
larger-labeled endpoint; report failure if no such subset exists.
This rule depends solely on the revealed center record and never consults unrevealed
neighborhoods.
Moreover, every selected subset automatically obeys $f \le 2|\mathcal{C}|$: charging each
chosen copy to one incident center assigns at most $2$ copies to each center vertex
(degree $2$) and at most $1$ copy to each kept center color (distinct colors), so
$f \le 2|\mathcal{C}_{\mathrm{vert}}| + |\mathcal{C}_{\mathrm{col}}| \le 2|\mathcal{C}|$.

We now prove that on the $1 - o(1)$ events of Lemmas~\ref{lem:cap} and~\ref{lem:local},
at least one eligible subset exists (so the selection succeeds) and any selected subset
satisfies items~2 and~3.

Every site of a copy incident to a center lies at distance at most $2$ from that center.
Therefore, copies chosen for distinct components of the center-distance-$\le 12$ graph
from Lemma~\ref{lem:local} have pairwise disjoint vertex and color sets (any shared site
would place two centers within distance $4 \le 12$).
Inside any component of size $1$ or $2$, all points incident to its centers and all their
sites lie inside the radius-$14$ ball of a center, which is acyclic by
Lemma~\ref{lem:local}(2).
In particular, no loop occurs on any center or its neighbors, two distinct copies at a
vertex have distinct other endpoints and distinct colors, and the underlying graph of any
subset of nonloop copies in the component is a forest.
We check all five possible component types (using that every center vertex in a $2$-center
component has at least $h$ early nonloop copies by Lemma~\ref{lem:local}(3)):
\begin{itemize}
\item \emph{One or two center colors (no center vertex):} choose one nonloop copy through
      $\widehat{S}$ for each kept center color. There are at most $2$ copies; they cannot
      be parallel by acyclicity, so they form one or two vertex-disjoint paths.
\item \emph{One center vertex $v$ (no center color):} by definition of $\widehat{S}$, $v$
      has at least $2$ nonloop copies by $\widehat{S}$. Choose any $2$; all colors at $v$
      are noncenter colors (hence kept) and distinct by acyclicity, giving a path of
      length $2$.
\item \emph{Two center vertices $v, w$:} all incident colors are noncenters (hence kept).
      Choose $2$ early nonloop copies at $v$ avoiding $w$ (at most $1$ copy joins $v$ and
      $w$ by acyclicity; $h - 1 \ge 2$). Then choose $2$ early nonloop copies at $w$
      avoiding $v$ and the $2$ colors used at $v$ (at most $3$ copies are excluded by
      acyclicity; $h - 3 \ge 2$). Each vertex outside $\{v, w\}$ receives at most $1$
      edge from each star, so the $4$ edges form a forest of maximum degree $2$ with
      distinct kept colors.
\item \emph{One center vertex $v$ and one center color $c$:} if $c$ is discarded, choose
      $2$ early nonloop copies at $v$ avoiding color $c$ (at most $1$ excluded; $h - 1 \ge 2$).
      If $c$ is kept, first pick one nonloop copy $P_c$ of $c$ through $\widehat{S}$.
      If $P_c$ is incident to $v$, add one early nonloop copy at $v$ of color distinct
      from $c$; otherwise add two early nonloop copies at $v$ of colors distinct from $c$.
      Every vertex other than $v$ receives at most $1$ edge from $P_c$ and at most $1$
      from $v$'s star, giving a forest of maximum degree $2$ with distinct kept colors.
\end{itemize}
Across all components, this constructs an eligible linear forest satisfying item~1, so the
lexicographic selection succeeds.
For any selected eligible family, orienting each nonempty path consistently deletes $f$
distinct tails, $f$ distinct heads, and $f$ distinct kept colors; together with the
$\Delta = q - n$ discarded colors, each of the three remaining classes has size
$k = n - f$, with $f \le 2|\mathcal{C}|$.
Every center vertex has both its tail and head deleted, and every center color is deleted
(either kept and used, or discarded). This proves items~1 and~2.

For item~3, let $v$ be the site of a surviving coordinate (a surviving tail, a surviving
head, or a surviving color); necessarily $v \notin \mathcal{C}$.
Suppose an early point $P$ contributes to this coordinate in its original direction and is
erased because some coordinate of $P$ at a site $w$ was deleted.
We must have $w \ne v$: if $v$ is a color, its single coordinate survives; if $v$ is a
vertex with one deleted coordinate (as a path endpoint), then $w = v$ forces $P$ to be a
loop at $v$, which lies within distance $3$ of the center on $v$'s forced path,
contradicting acyclicity of the radius-$50$ ball.
Since $w$ has a deleted coordinate, either $w \in \mathcal{C}$ (so $v, P, w$ is a simple
path of length $2$ from $v$ to a center) or $w \notin \mathcal{C}$ lies on a chosen copy
$Q$ incident to some center $z \in \mathcal{C}$.
In the latter case, $v, P, z$ is a simple path of length $2$ if $P = Q$, and
$v, P, w, Q, z$ is a simple path of length $4$ if $P \ne Q$ (as $v, w, z$ are distinct
sites and $P, Q$ are distinct points).
Thus $P$ is the first point on a simple path of length at most $4$ from $v$ to some center
$z$.
At most two centers can lie within distance $4$ of $v$ (three such centers would have
pairwise distances at most $8 \le 12$, contradicting Lemma~\ref{lem:local}(3)), and for
each such center $z$, the simple path from $v$ to $z$ is unique by acyclicity of the
radius-$50$ ball about $z$.
Hence at most $2$ early points at the surviving coordinate of $v$ can be erased.
Finally, at most $3f + \Delta \le 6n^{0.56} + \sqrt{n}$ coordinates are deleted, and by
Lemma~\ref{lem:local}(1) each site has $O(\log n)$ incidences through $T$, so at most
$O(n^{0.56}\log n)$ early points are erased in total.
\end{proof}

\section{Completing the paths and proving the main theorems}\label{sec:finish}

\subsection{Exact conditional distribution of the remaining triples}\label{sec:residual}

Continue in the oriented Poisson-plus-loops process for $n \le q \le q_0$.
Perform the following two-stage exposure without conditioning on any unrevealed local
events from Lemma~\ref{lem:local}:
\begin{enumerate}
\item Reveal $\mathcal{C}$ and all points incident to $\mathcal{C}$ through $T$. Compute
      $\widehat{S}$, the kept and discarded colors, and the forced path family of
      Lemma~\ref{lem:paths} (reporting failure if none exists).
      Let $D_{\mathrm{tail}}, D_{\mathrm{head}}, D_{\mathrm{col}}$ be the deleted
      coordinates, and form the three \emph{disjoint} tagged coordinate classes
      $R_{\mathrm{tail}} = ([n] \setminus D_{\mathrm{tail}}) \times \{\mathrm{tail}\}$,
      $R_{\mathrm{head}} = ([n] \setminus D_{\mathrm{head}}) \times \{\mathrm{head}\}$,
      and $R_{\mathrm{col}} = ([q] \setminus D_{\mathrm{col}}) \times \{\mathrm{col}\}$,
      each of size $k = n - f$ (treating tail and head coordinates of the same physical
      vertex separately).
\item Expose the early streams (on $[0, p_*]$) of \emph{all} ordered cells $(i, j, c)$
      having at least one deleted coordinate ($i \in D_{\mathrm{tail}}$ or
      $j \in D_{\mathrm{head}}$ or $c \in D_{\mathrm{col}}$), including empty cells, in
      their original orientations.
      For each surviving tagged coordinate
      $v \in R_{\mathrm{tail}} \cup R_{\mathrm{head}} \cup R_{\mathrm{col}}$,
      let $b_v$ be the number of erased early points at coordinate $v$ and put
      $h_v = h - b_v$.
      Also reveal the total number $M$ of early points in the unexposed box
      $K_{\mathrm{rem}} = R_{\mathrm{tail}} \times R_{\mathrm{head}} \times R_{\mathrm{col}}$ and the
      indicator $E_{\mathrm{simple}}$ that every cell in $K_{\mathrm{rem}}$ has count at most $1$.
\end{enumerate}

\paragraph{Exact conditional law.}
For almost every compatible record where Stage~1 succeeds and $E_{\mathrm{simple}}$ holds,
the support $H$ of early points in $K_{\mathrm{rem}} = R_{\mathrm{tail}} \times R_{\mathrm{head}} \times R_{\mathrm{col}}$
is \emph{exactly} a uniform $M$-subset of $K_{\mathrm{rem}}$ conditioned solely on the coordinate degree
lower bounds $d_H(v) \ge h_v$ for all
$v \in R_{\mathrm{tail}} \cup R_{\mathrm{head}} \cup R_{\mathrm{col}}$.

To verify this despite the data-dependent selection of the box $K_{\mathrm{rem}}$, fix the discrete
choices in a compatible record $r$ (the center set $\mathcal{C}$, the forced paths, the
deleted sets, and $M$), which fixes the residual box $K_{\mathrm{rem}}$.
Because every center vertex lies in $D_{\mathrm{tail}} \cap D_{\mathrm{head}}$ and
every center color lies in $D_{\mathrm{col}}$, every cell incident to $\mathcal{C}$ lies
outside $K_{\mathrm{rem}}$ (even if a forced early edge was reversed when orienting its path).
Hence, for any candidate simple support $A \subseteq K_{\mathrm{rem}}$ of size $M$, the exposed
outside data already settle every center test on $\mathcal{C}$ and every deleted
coordinate at noncenters, while each surviving tagged coordinate $v$ passes its noncenter
test $\ge h$ if and only if $d_A(v) + b_v \ge h$, i.e.\ $d_A(v) \ge h_v$.
When these bounds hold, combining $A$ with the exposed outside data reproduces the exact
center set $\mathcal{C}$, all streams incident to $\mathcal{C}$ through $T$, $\widehat{S}$,
the forced paths, the deleted sets, and all Stage~2 streams; early arrival times inside
$K_{\mathrm{rem}}$ and late streams on $(p_*, T]$ outside $\mathcal{C}$ never enter Stages~1--2.
Integrating out those unused times on this fixed-box branch, the joint measure of the
exposed record $dr$ and simple residual support $A \subseteq K_{\mathrm{rem}}$ has density
\[
 \nu(dr)\, e^{-k^3 \lambda}\lambda^M\,
 \mathbf{1}_{\{|A| = M,\ A \subseteq K_{\mathrm{rem}},\ d_A(v) \ge h_v \text{ for all } v\}},
 \qquad \lambda = \frac{p_*}{2q},
\]
where $\nu$ depends only on the exposed cells and the tests they alone settle.
Normalizing in $A$ yields the exact uniform conditional kernel on admissible $M$-subsets
of $K_{\mathrm{rem}}$.

\paragraph{Good records and cycle expansion.}
Before erasures, the total number of early points is $\mathrm{Poi}(n^2 p_* / 2)$, which
deviates from its mean $n(\log\frac{n}{\Delta+1} - \sqrt{\log n})$ by at most $n^{2/3}$
w.h.p.\ by Chebyshev's inequality.
The probability that any cell in $[n] \times [n] \times [q]$ receives two or more early
points is at most $n^2 q (p_*/(2q))^2 / 2 = O((\log n)^2 / n) = o(1)$, so
$E_{\mathrm{simple}}$ holds w.h.p.
Call an exposed record \emph{good} if Stage~1 succeeds, $E_{\mathrm{simple}}$ holds, and
\begin{align*}
 &f \le 2n^{0.56}, \qquad k = n - f, \qquad
  M = n\left(\log\frac{n}{\Delta + 1} - \sqrt{\log n}\right) + O(n^{2/3}), \\
 &0.48k\log k \le M \le 1.05k\log k, \qquad M/k = (1 + o(1))\ell_q, \\
 &h - 2 \le h_v \le h \text{ for all } v, \qquad
  |U_1| \le k^{0.7}, \quad \text{where } U_1 = \{y \in R_{\mathrm{head}} : h_y \ne h\}.
\end{align*}
Combining the early-count bounds with Lemmas~\ref{lem:local} and~\ref{lem:paths}, the
exposed record is good with probability $1 - o(1)$ uniformly for $n \le q \le q_0$.
Notice also that since $n - 2n^{0.56} \le k \le n$, we have
$0 \le \log n - \log k = O(n^{-0.44})$, so
$|h_v - \lceil 10^{-4}\log k\rceil| \le 3$ for all $v$ and large $n$.

Define the fixed bijection $J \colon R_{\mathrm{head}} \to R_{\mathrm{tail}}$ by mapping
the unused head at the start of each oriented forced path to the unused tail at the end of
that same path, and mapping each vertex outside the forced paths from its head tag to its
tail tag.
All heads outside $U_1$ share the common lower bound $h$.
Applying Lemma~\ref{lem:partial} at part size $k$ conditionally on each good record with
uniform failure envelope $a_k \to 0$, the averaged failure probability is at most
$\Pr(\text{record not good}) + \sup_{k \ge n - 2n^{0.56}} a_k = o(1)$ (uniformly for
$n \le q \le q_0$).
Hence, with probability $1 - o(1)$, the residual triple system $H$ contains at least
\[
 \exp\bigl(k(\log(M/k) - 2) - o(k)\bigr)
 = \exp\bigl(n(\log\ell_q - 2) - o(n)\bigr)
\]
perfect matchings $A$ such that $JP_A$ is a single $k$-cycle on $R_{\mathrm{tail}}$
(using $f\log\log n = o(n)$).

We verify that each such matching $A$ expands with the forced paths to a distinct directed
rainbow Hamilton cycle on $[n]$ available by $S$:
\begin{itemize}
\item \emph{Single cycle on $[n]$:} following $A$ from a tail in $R_{\mathrm{tail}}$ to a
      head in $R_{\mathrm{head}}$, then traversing the forced path (if any) to its end in
      $R_{\mathrm{tail}}$, executes precisely the map $JP_A$. Since no forced path forms a
      cycle, the union of $A$ and the forced paths is a single directed Hamilton cycle on
      $[n]$ if and only if $JP_A$ is a single $k$-cycle.
\item \emph{No artificial loops:} no vertex of a forced path lies in both $R_{\mathrm{tail}}$
      and $R_{\mathrm{head}}$, and for any vertex $v$ outside the paths, a loop $(v,v,c) \in A$
      would create a fixed point $(JP_A)(v) = J(v) = v$, impossible for a single $k$-cycle
      with $k > 1$.
\item \emph{Rainbow and no reused forced copy:} the $f$ forced copies use distinct colors
      in $D_{\mathrm{col}}$ and the $k$ edges of $A$ use all $k$ distinct colors in
      $R_{\mathrm{col}} = [q] \setminus D_{\mathrm{col}}$, so all $n$ colors are pairwise
      distinct and no forced copy can be reused in $A$.
\item \emph{Distinct traversals and availability:} on $E_{\mathrm{simple}}$ each edge of
      $A$ identifies a unique early copy in $R_{\mathrm{tail}} \times R_{\mathrm{head}} \times R_{\mathrm{col}}$,
      so distinct matchings yield distinct directed traversals (with parallel copies
      distinguished). Intersecting with the $1 - o(1)$ events $p_* < S$ and $\widehat{S} = S$,
      every forced edge and every early edge of $A$ is present by time $S$.
\end{itemize}
Finally, every edge of $A$ keeps its original orientation, so each constructed directed
Hamilton cycle disagrees with the original orientations in at most $f \le 2n^{0.56}$ edges.

\subsection{Recovering the undirected count}\label{sec:undirected}

Let $\mathcal{D}$ denote the collection of all undirected nonloop Poisson copies, their
arrival times, and their colors through $T$.
Both the capped stopping time $S$ and the number $X$ of undirected rainbow Hamilton cycles
present at $S$ are deterministic functions of $\mathcal{D}$.
The original orientations of all nonloop copies are independent fair coin flips,
independent of $\mathcal{D}$ and of the artificial loops.

Set $b_{\mathrm{flip}} = \lfloor n^{0.6}\rfloor$, and let $Z$ count \emph{all} directed
traversals (up to cyclic shift) of the $X$ undirected rainbow Hamilton cycles at $S$ that
disagree with the original orientations on at most $b_{\mathrm{flip}}$ edges.
Since $f \le 2n^{0.56} \le b_{\mathrm{flip}}$ for large $n$, Section~\ref{sec:residual}
yields that for every fixed $\delta > 0$, uniformly for $n \le q \le q_0$,
\[
 \Pr\bigl(Z \ge L_0\bigr) = 1 - o(1),
 \qquad L_0 = \exp\bigl(n(\log\ell_q - 2 - \delta/8)\bigr).
\]
Fix $\mathcal{D}$.
Each of the $X$ undirected rainbow Hamilton cycles at $S$ uses $n$ distinct nonloop copies
and has exactly $2$ directed traversals; each traversal agrees with the independent fair
orientations on at least $n - b_{\mathrm{flip}}$ edges with probability
$2^{-n}\sum_{i=0}^{b_{\mathrm{flip}}} \binom{n}{i}$.
By linearity of expectation (requiring no independence between cycles and no knowledge of
how forced paths were chosen),
\[
 \mathbb{E}[Z \mid \mathcal{D}]
 = 2X \cdot 2^{-n} \sum_{i=0}^{b_{\mathrm{flip}}} \binom{n}{i}
 = X \exp(-n\log 2 + o(n)),
\]
since $\sum_{i=0}^{b_{\mathrm{flip}}}\binom{n}{i} \le (b_{\mathrm{flip}} + 1) n^{b_{\mathrm{flip}}} = \exp(O(n^{0.6}\log n)) = \exp(o(n))$.
Let $\phi(\mathcal{D}) = \Pr(Z < L_0 \mid \mathcal{D})$.
Then $\mathbb{E}[\phi(\mathcal{D})] = \Pr(Z < L_0) = o(1)$, so by Markov's inequality
$\Pr(\phi(\mathcal{D}) \le 1/2) = 1 - o(1)$.
On the event $\{\phi(\mathcal{D}) \le 1/2\}$, we have $\mathbb{E}[Z \mid \mathcal{D}] \ge \frac{1}{2}L_0$
and hence
\[
 X \ge \frac{1}{2} L_0 \exp(n\log 2 - o(n)) \ge \exp(\Psi_q - \delta n / 4)
\]
for all large $n$.
Thus $\Pr_{\mathrm{Poisson}}(X \ge \exp(\Psi_q - \delta n/4)) = 1 - o(1)$ uniformly for
$n \le q \le q_0$.

\subsection{The simple process and all palette sizes}\label{sec:all-q}

Fix $\delta > 0$.
For $n \le q \le q_0$, apply Lemma~\ref{lem:cap} with $L = \exp(\Psi_q - \delta n / 4)$.
Since $\mathbb{E}_{\mathrm{Poisson}}[F_L(X)] \ge \Pr_{\mathrm{Poisson}}(X \ge L) = 1 - o(1)$,
Lemma~\ref{lem:cap} gives $\mathbb{E}_{\mathrm{simple}}[F_L(X)] = 1 - o(1)$, and hence
$\Pr_{\mathrm{simple}}(X < L/2) \le 2(1 - \mathbb{E}_{\mathrm{simple}}[F_L(X)]) = o(1)$.
By Lemma~\ref{lem:cap}, $S = \max\{\sigma_2, \sigma_c\} < T$ w.h.p., so $X = R_\tau$
w.h.p.\ in the coupled simple process.
Therefore, uniformly over $n \le q \le q_0$,
\begin{equation}\label{eq:low-short}
 \Pr_q\bigl(R_\tau \ge \exp(\Psi_q - \delta n / 2)\bigr) = 1 - o(1).
\end{equation}

Now consider $q \ge q_0 = n + \lfloor\sqrt{n}\rfloor$, where $\ell_q = \frac{1}{2}\log n$
and $\Psi_q = \Psi_* := n(\log\log n - 2)$ is constant in $q$.
Let $X_q$ denote the number of rainbow Hamilton cycles in the simple graph at $\sigma_2$.
At $q = q_0$, Lemma~\ref{lem:large} gives $\sigma_c < \sigma_2$ w.h.p., so
$X_{q_0} = R_\tau$ w.h.p.\ and~\eqref{eq:low-short} implies
$\Pr(X_{q_0} \ge \exp(\Psi_* - \delta n/2)) = 1 - o(1)$.
Set $z = \exp(-\exp(-\Psi_* + 3\delta n / 4)) \in (0, 1)$.
On $\{X_{q_0} \ge \exp(\Psi_* - \delta n/2)\}$ we have
$z^{X_{q_0}} \le \exp(-e^{\delta n/4})$, so $\mathbb{E}[z^{X_{q_0}}] = o(1)$.
Applying Lemma~\ref{lem:lap} conditionally on the uncolored graph at $\sigma_2$ gives
\[
 \sup_{q \ge q_0} \mathbb{E}[z^{X_q}] \le \mathbb{E}[z^{X_{q_0}}] = o(1).
\]
On $\{X_q < \exp(\Psi_* - \delta n)\}$ we have $z^{X_q} \ge \exp(-e^{-\delta n/4}) = 1 - o(1)$,
whence $\sup_{q \ge q_0} \Pr(X_q < \exp(\Psi_* - \delta n)) = o(1)$.
Combining this with $\sup_{q \ge q_0} \Pr_q(\sigma_c \ge \sigma_2) = o(1)$ from
Lemma~\ref{lem:large} yields
\[
 \sup_{q \ge q_0} \Pr_q\bigl(R_\tau < \exp(\Psi_* - \delta n)\bigr) = o(1).
\]
Together with~\eqref{eq:low-short}, this proves the uniform lower bound of
Theorem~\ref{thm:count}.
Because $\exp(\Psi_q - \delta n) \ge 1$ for large $n$ and $\tau_{\mathrm{RH}} \ge \tau$
deterministically, this also proves $\sup_{q \ge n}\Pr_q(\tau_{\mathrm{RH}} \ne \tau \text{ or } \tau = \infty) = o(1)$
and $\tau_c < \tau_2 = \tau_{\mathrm{RH}}$ uniformly for $q \ge q_0$.

To complete Theorem~\ref{thm:hitting}, we verify that $\tau_2 < \tau_c$ w.h.p.\ at $q = n$.
At time $p = \frac{3\log n}{2n}$ in the simple process, the probability that a vertex has
degree at most $1$ is at most $(1 + np)(1 - p)^{n-2} = O(n^{-3/2}\log n)$, so
$\sigma_2 \le p$ w.h.p.\ by a union bound.
On the other hand, the expected number of missing colors at time $p$ is
$n(1 - p/n)^N \sim n^{1/4}$, and the indicators of missing colors have nonpositive
pairwise covariance since $1 - 2p/n \le (1 - p/n)^2$; Chebyshev's inequality therefore
gives $\sigma_c > p \ge \sigma_2$ w.h.p.
This completes the proof of Theorem~\ref{thm:hitting}.

\subsection{Upper bound for a sublinear surplus}\label{sec:upper}

Let $q = n + \Delta$ with $0 \le \Delta = o(n)$, and set
\[
 p^+ = \frac{2(\ell_q + \sqrt{\log n})}{n}.
\]
Since $np^+ \ge \log n + 2\sqrt{\log n}$, the expected number of vertices of degree at
most $1$ at $p^+$ in the simple process is at most
$n(1 + np^+)(1 - p^+)^{n-2} = O(\log n \cdot e^{-2\sqrt{\log n}}) = o(1)$, so
$\sigma_2 \le p^+$ w.h.p.
For color coverage at $p^+$, the expected number of missing colors is at most
\[
 q\left(1 - \frac{p^+}{q}\right)^N
 \le q\exp\left(-\frac{n - 1}{q}\bigl(\ell_q + \sqrt{\log n}\bigr)\right).
\]
If $\Delta \le n^{3/4}$, then $(n-1)/q = 1 - O(n^{-1/4})$ and $ne^{-\ell_q} \le \Delta + 1$,
so this expectation is $(1 + o(1))ne^{-\ell_q}e^{-\sqrt{\log n}} = o(\Delta + 1)$.
If $\Delta > n^{3/4}$ (with $\Delta = o(n)$), then $\ell_q = \frac{1}{2}\log n$ and
$(n-1)/q = 1 - o(1)$, so this expectation is $n^{1/2 + o(1)} = o(\Delta + 1)$.
In both cases, Markov's inequality implies that w.h.p.\ at most $\Delta$ colors are
missing at $p^+$, so $\sigma_c \le p^+$ and hence $\max\{\sigma_2, \sigma_c\} \le p^+$ w.h.p.

At the deterministic time $p^+$, the expected number of undirected rainbow Hamilton cycles
in the simple process is
\[
 \mathbb{E}[R_{p^+}]
 = \frac{(n - 1)!}{2}\,(p^+)^n\,\frac{q!}{\Delta!\, q^n}.
\]
By Stirling's formula, $\log((n-1)!/2) = n\log n - n + O(\log n)$,
$\log((p^+)^n) = n\log(2\ell_q) - n\log n + o(n)$ (as $\ell_q \ge \frac{1}{2}\log n$), and
\[
 \log\frac{q!}{\Delta!\, q^n}
 = -n + \Delta\log\frac{q}{\Delta} + O(\log n)
 = -n + o(n)
\]
(taking $0\log\infty = 0$ when $\Delta = 0$, and using $(\Delta/q)\log(q/\Delta) \to 0$
when $\Delta \ge 1$ and $\Delta = o(n)$).
Therefore $\mathbb{E}[R_{p^+}] = \exp(\Psi_q + o(n))$.
Since $R_\tau \le R_{p^+}$ on $\{\max\{\sigma_2, \sigma_c\} \le p^+\}$, Markov's
inequality yields $\Pr_q(R_\tau > \exp(\Psi_q + \delta n)) = o(1)$ for every fixed
$\delta > 0$.
This completes the proof of Theorem~\ref{thm:count}.

\section{Reproducible finite checks}\label{sec:checks}

The proofs of Theorems~\ref{thm:hitting} and~\ref{thm:count} are entirely analytic and
rely on no numerical assumptions.
As an independent sanity check on the finite algebraic identities, rational tail
exponents, and conditioning symmetries used in the proof, the companion archive
\texttt{paper/checks/} provides self-contained Python scripts (run via \texttt{sh replay.sh}
with no external dependencies) mapped in Table~\ref{tab:checks}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}X@{}}
\toprule
Script & Paper statement tested & Finite verification performed \\
\midrule
\texttt{core.py} & Lemmas~\ref{lem:core}, \ref{lem:star}, \ref{lem:local} & Exact rational verification of tail rates and $C_{\mathrm{star}}$ \\
\texttt{reverse.py} & Lemma~\ref{lem:reverse} & Exact mark-completion counts and survival moments ($n=2,3,4$) \\
\texttt{local.py} & Lemmas~\ref{lem:rowentropy}, \ref{lem:star} & Replacement identity on $2$-cube ($6144$ tests) and candidate counts \\
\texttt{join.py} & Lemmas~\ref{lem:firstreturn}, \ref{lem:join} & Exact integral on all $8$-letter cycle types and determinant moments \\
\texttt{partial.py} & Lemma~\ref{lem:partial} & Exhaustive $6$-letter projection, parity, and agreement bounds \\
\texttt{stopping.py} & Lemmas~\ref{lem:cap}, \ref{lem:large}, \ref{lem:lap} & $K_4$ clipped stopping-time comparison and two-color averaging \\
\texttt{paths.py} & Lemma~\ref{lem:paths} & $13$ acyclic center neighborhoods ($1378$ orientations, $2$-loss check) \\
\texttt{residual.py} & Sections~\ref{sec:residual}, \ref{sec:undirected} & Residual floor equivalence ($n=4,q=5$) and traversal identity \\
\texttt{stress\_tests.py} & Sections~\ref{sec:floor}, \ref{sec:transfer}--\ref{sec:finish} & Ordered-draw residual law, loop-free/pair-free negative controls, $K_4$/$K_5$, exact rational exponent bounds \\
\texttt{adaptive\_and\_k4.py} & Sections~\ref{sec:intro}, \ref{sec:floor}, \ref{sec:finish} & Adaptive exposure uniformity ($28{,}056$ records), exact $K_4$ stopped process, strict rational bounds \\
\bottomrule
\end{tabularx}
\caption{Map from finite verification scripts in \texttt{paper/checks/} to the statements tested.}
\label{tab:checks}
\end{table}

\paragraph{Acknowledgments.}
This work was developed with material assistance from Beyond, the research system operated
by Nth Research Collective. The author takes sole responsibility for all results, proofs,
and text.


\begin{thebibliography}{12}
\bibitem{BF}
D.~Bal and A.~M.~Frieze,
Rainbow matchings and Hamilton cycles in random graphs,
\emph{Random Structures \& Algorithms} \textbf{48} (2016), 503--523.

\bibitem{Boccara}
G.~Boccara,
Nombre de repr\'esentations d'une permutation comme produit de deux cycles de longueurs donn\'ees,
\emph{Discrete Mathematics} \textbf{29} (1980), 105--134.

\bibitem{CF}
C.~Cooper and A.~M.~Frieze,
Multi-coloured Hamilton cycles in random edge-coloured graphs,
\emph{Combinatorics, Probability and Computing} \textbf{11} (2002), 129--133.

\bibitem{Ferber}
A.~Ferber,
Closing gaps in problems related to Hamilton cycles in random graphs and hypergraphs,
\emph{Electronic Journal of Combinatorics} \textbf{22} (2015), P1.61.

\bibitem{FK}
A.~Ferber and M.~Krivelevich,
Rainbow Hamilton cycles in random graphs and hypergraphs,
in \emph{Recent Trends in Combinatorics}, IMA Volumes in Mathematics and its Applications
\textbf{159}, Springer, 2016, pp.~167--189.

\bibitem{Frieze}
A.~M.~Frieze,
\emph{Hamilton Cycles in Random Graphs: a bibliography},
Section~2.6.1, Problem~7, \href{https://arxiv.org/abs/1901.07139v28}{arXiv:1901.07139v28} (2019--2026).

\bibitem{FLo}
A.~M.~Frieze and P.-S.~Loh,
Rainbow Hamilton cycles in random graphs,
\emph{Random Structures \& Algorithms} \textbf{44} (2014), 328--354.

\bibitem{FM}
A.~M.~Frieze and B.~D.~McKay,
Multicolored trees in random graphs,
\emph{Random Structures \& Algorithms} \textbf{5} (1994), 45--56.

\bibitem{GK}
R.~Glebov and M.~Krivelevich,
On the number of Hamilton cycles in sparse random graphs,
\emph{SIAM Journal on Discrete Mathematics} \textbf{27} (2013), 27--42.

\bibitem{K1}
J.~Kahn,
Hitting times for Shamir's problem,
\emph{Transactions of the American Mathematical Society} \textbf{375} (2022), 627--668.

\bibitem{K2}
J.~Kahn,
Asymptotics for Shamir's problem,
\emph{Advances in Mathematics} \textbf{422} (2023), 109019.

\bibitem{LL}
J.~Le\'on and X.~Liu,
Hitting time for loose Hamilton cycles in the random hypergraph process,
\href{https://arxiv.org/abs/2610.29894}{arXiv:2610.29894} (2026).
\end{thebibliography}
\end{document}